\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,array,microtype}
\usepackage[dvipsnames]{xcolor}
\PassOptionsToPackage{hyphens}{url}
\usepackage{hyperref}
\definecolor{darkblue}{rgb}{0,0,0.7}
\hypersetup{colorlinks=true,citecolor=darkblue,linkcolor=darkblue,urlcolor=darkblue,
 pdftitle={On stretched Littlewood--Richardson polynomials},
 pdfauthor={Zachary Slonim},pdfsubject={The finiteness and multiplicity-three conjectures of King, Tollu and Toumazet}}
\newcommand{\defn}[1]{\emph{\textcolor{darkblue}{#1}}}
\makeatletter
\def\th@attributed{\itshape}
\def\th@plain{\thm@notefont{}\itshape}
\def\th@definition{\thm@notefont{}\normalfont}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\theoremstyle{attributed}
\newtheorem{mainthm}[theorem]{Theorem}
\theoremstyle{plain}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\title[On stretched LR polynomials]{On stretched Littlewood--Richardson polynomials}
\author[Zachary Slonim]{Zachary Slonim$^\star$}
\date{December 14, 2026}
\thanks{\thinspace $^\star$Department of Mathematics, UCLA, Los Angeles, CA 90095, USA.
 Email: \texttt{zachslonim@math.ucla.edu}}
\begin{document}
\begin{abstract}
We prove two conjectures of King, Tollu and Toumazet on stretched
Littlewood--Richardson polynomials $P(N)=c^{N\nu}_{N\lambda,N\mu}$.
For each fixed integer $k$, only finitely many such polynomials
satisfy $P(1)=k$. When $k=3$, they are exactly $2N+1$ and
$(N+1)(N+2)/2$. For the first result, we use determinantal
semi-invariants of quivers and curves in Grassmannians to bound
the number of rows needed after factorization and duality.
We then apply a geometric lemma of Garber, Pak and Slonim on
polytopes with a fixed set of normals and a bounded positive number
of lattice points. For the second result, we show that in the stable
case the two quiver moduli spaces are surfaces. Their Hilbert
polynomials are then determined by their values at $-1,0,1$.
\end{abstract}
\maketitle

\section{Introduction}
\subsection{Historical background}
The \defn{Littlewood--Richardson coefficients} are the structure
constants for multiplication in the Schur basis of the ring of
symmetric functions,
\[
        s_\lambda s_\mu=\sum_\nu c^\nu_{\lambda,\mu}s_\nu .
\]
Here $\lambda,\mu,\nu$ are partitions and a nonzero coefficient
requires $|\lambda|+|\mu|=|\nu|$. The same numbers give tensor
product multiplicities for the general linear group and intersection
numbers of Schubert varieties in Grassmannians. We will use all
three interpretations. See~\cite{Ful97,Mac95} for background.

For a positive integer $N$, put
$N\lambda=(N\lambda_1,N\lambda_2,\ldots)$. A first question about
stretching is whether a zero coefficient can become positive.
This question acquired particular importance in Klyachko's work
on the possible spectra of sums of Hermitian matrices~\cite{Kly98}.
The saturation theorem of Knutson and Tao~\cite{KT99} gives
\[
 c^\nu_{\lambda,\mu}>0
     \quad\Longleftrightarrow\quad
 c^{N\nu}_{N\lambda,N\mu}>0
 \qquad\text{for each }N\ge1.
\]
For the connection with Horn's problem, see Fulton's
survey~\cite{Ful00}.

The hive model of Knutson and Tao~\cite[Appendix~2]{KT99} also gives a way to study the
\emph{values} of the stretched coefficients. Fixing the three
boundary partitions gives a rational polytope
$Q^\nu_{\lambda,\mu}$ whose integer points are counted by the
coefficient. Multiplying the boundary by $N$ dilates the polytope
by $N$. Thus, in suitable coordinates,
\begin{equation}\label{eq:hive-intro}
   c^{N\nu}_{N\lambda,N\mu}
      =\bigl|NQ^\nu_{\lambda,\mu}\cap\mathbb Z^D\bigr|.
\end{equation}
See~\cite{PV05} for the relationship between hives and the
polyhedral models coming from the tableau rule.
Ehrhart theory~\cite{BR15} gives a quasipolynomial in $N$.
Since hive vertices can be nonintegral, the disappearance of the
period calls for an explanation.

Derksen and Weyman~\cite[Cor.~3]{DW02} used quiver semi-invariants
to prove that there is a polynomial $P^\nu_{\lambda,\mu}$ with
\[
       P^\nu_{\lambda,\mu}(N)=c^{N\nu}_{N\lambda,N\mu}
                   \qquad (N=1,2,\ldots).
\]
Rassart~\cite[Cor.~4.2]{Ras04} gave another proof using vector
partition functions and chamber complexes. See also~\cite{Tha25}.
We call $P^\nu_{\lambda,\mu}$ the \defn{stretched LR polynomial}
of the triple. When it is nonzero, its constant term is one and
its degree is the dimension of the hive polytope.

King, Tollu and Toumazet (KTT) asked how much of this polynomial
is determined by its value at one~\cite[Conj.~3.3]{KTT04}.
For the three smallest values the answer is the entire polynomial.
\[
\renewcommand{\arraystretch}{1.3}
\begin{array}{c|ccc}
 c^\nu_{\lambda,\mu} & 0 & 1 & 2\\ \hline
 P^\nu_{\lambda,\mu}(N) & 0 & 1 & N+1
\end{array}
\]
The first case is saturation. The second is Fulton's conjecture,
proved by Knutson, Tao and Woodward~\cite[Section~6.1]{KTW04}.
Ikenmeyer~\cite[Thm.~1.1]{Ike16} proved the third case using
hive flows, and Sherman~\cite[Thm.~1.1]{She17} extended it to
quiver semi-invariants. Chaput and Ressayre~\cite{CR25} proved
that when $c^\nu_{\lambda,\mu}=2$, multiplying each row length
by $q$ and repeating each row $p$ times in all three partitions
gives the coefficient $\binom{p+q}{p}$.

KTT also posed the corresponding questions for Kostka numbers.
The connection is especially direct. For $\lambda$ and $\mu$
of the same size, let $K_{\lambda,\mu}$ count semistandard Young
tableaux of shape $\lambda$ and content $\mu$. Set $l=\ell(\mu)$
and define
\[
        \tau_i=\sum_{j=i}^l\mu_j,\qquad
        \sigma_i=\sum_{j=i+1}^l\mu_j
        \qquad(1\le i\le l).
\]
The rows of $\tau/\sigma$ have lengths $\mu_i$ and occupy
disjoint sets of columns. Thus its skew Schur function is
$\prod_i h_{\mu_i}$. Taking the coefficient of $s_\lambda$
and then applying the same argument after stretching gives
\begin{equation}\label{eq:kostka-embedding}
 K_{N\lambda,N\mu}=c^{N\tau}_{N\sigma,N\lambda}
                \qquad(N\ge1),
\end{equation}
as in~\cite[Eq.~(1.5)]{KTT04}.
Prasad~\cite[Thm.~7.6]{Pra26} treated the case of a rectangular
shape and Kostka number three. Garber, Pak and Slonim
\cite[Thms.~1.1 and~1.2]{GPS26} proved finiteness for each fixed
Kostka number and classified the polynomials for Kostka number
three, leaving both questions open for general LR coefficients
\cite[Sections~1.3 and~8.2]{GPS26}.

\subsection{Main results}
We prove the finiteness and classification assertions
of~\cite[Conj.~3.3]{KTT04} for LR coefficients.

\begin{mainthm}[formerly KTT's conjecture]\label{thm:main}
For each integer $k$, the set
\[
  \mathcal P_k=\left\{P^\nu_{\lambda,\mu}(N):
      \lambda,\mu,\nu\text{ partitions},\quad c^\nu_{\lambda,\mu}=k
   \right\}
\]
is finite.
\end{mainthm}

There is no bound on the sizes or the numbers of parts of the
partitions in this statement. The first value of $k$ for which
the polynomial is not unique is three.

\begin{mainthm}[formerly KTT's conjecture]\label{thm:three}
If $c^\nu_{\lambda,\mu}=3$, then
\[
 P^\nu_{\lambda,\mu}(N)=2N+1
 \qquad\text{or}\qquad
 P^\nu_{\lambda,\mu}(N)=\frac{(N+1)(N+2)}{2}.
\]
Both polynomials occur.
\end{mainthm}

By~\eqref{eq:kostka-embedding}, Theorems~\ref{thm:main}
and~\ref{thm:three} extend the two main results of~\cite{GPS26}
to arbitrary LR triples. In fact both polynomials in
Theorem~\ref{thm:three} already occur in the Kostka specialization.
Consider
\[
 K_{(4N,2N),(2N,2N,2N)}
 \qquad\text{and}\qquad
 K_{(3N,N),(N,N,N,N)}.
\]
In the first tableau all $2N$ ones must start the top row. The
bottom row is determined by its number of twos, which can be any
integer from zero to $2N$. In the second tableau the $N$ ones
again sit above the entire bottom row. The multiplicities of
$2,3,4$ in that row can be any weak composition of $N$ into three
parts. In either case the unused entries fill the rest of the top
row uniquely. This proves the occurrence assertion.

\subsection{Why the rank matters}
The specialization in~\eqref{eq:kostka-embedding} is strict even
at the level of polynomials. Indeed, for every nonzero stretched
Kostka polynomial $f$ of degree $d$, Garber, Pak and Slonim
\cite[Lemma~1.3]{GPS26} show that
\[
       \sum_{N\ge0} f(N)z^N
          =\frac{h^*(z)}{(1-z)^{d+1}},
          \qquad h^*(z)\in\mathbb Z_{\ge0}[z].
\]
Since $h^*(0)=1$, comparing coefficients of $z$ gives
$f(1)\ge d+1$. For general LR coefficients this inequality can
fail. In partition notation the example of
Belkale~\cite[Example~3.7]{Bel03} is
\[
 \lambda=\mu=(3,3,2,2,1,1),\qquad
 \nu=(4,4,4,3,3,2,2,2).
\]
Here the LR coefficient is six. Chaput and Ressayre~\cite[Example~1
of the arXiv version]{CR25} computed the stretching polynomial and
found that it has degree six. Thus it cannot be a stretched Kostka
polynomial.

The degree bound is used in~\cite[Section~6]{GPS26} to bound the
number of rows needed for each factor of a stretched Kostka
polynomial. The example explains why that step requires a different
argument in the LR setting. The last step of their proof, however,
applies to both problems. By the geometric lemma of Garber, Pak
and Slonim~\cite[Lemma~1.4]{GPS26}, for a fixed integer matrix $A$
there are, up to integer translation, only finitely many polytopes
$\{x:Ax\le b\}$ with integral $b$ and between one and $k$ lattice
points. In bounded rank, the matrices of the hive inequalities
come from a finite list. Thus it suffices to bound the rank needed
to realize each nonconstant factor. We give a short proof of the
fixed-rank step in Lemma~\ref{lem:bounded-rank}.

\subsection{Structure of the paper}
Section~\ref{sec:reductions} sets up the quiver notation and
reduces both questions to triples for which the proper Horn
inequalities are strict for both the rows and the columns.
Section~\ref{sec:sheaves} studies the cokernel of the quiver
differential and Section~\ref{sec:mixed} proves uniqueness of the
mixed factor of its determinant.
In Section~\ref{sec:canonical} we deduce the estimate for the
anticanonical weight. Section~\ref{sec:curve-rank} uses Schubert
curves to bound the rank and completes the proof of
Theorem~\ref{thm:main}. Section~\ref{sec:three} returns to the
determinant to prove Theorem~\ref{thm:three}.

For the geometric part of the finiteness proof, one may read
Section~\ref{sec:reductions}, take Corollary~\ref{cor:flag-margin}
as given and proceed to Section~\ref{sec:curve-rank}.
Readers interested only in $k=3$ can go directly from
Lemma~\ref{lem:mixed-ranks} to Section~\ref{sec:three}.

\section{Flags, quivers and the reduction to strict triples}
\label{sec:reductions}

\subsection{Conventions for quivers}
We work over $\mathbb C$. A general point is a point of a suitably
chosen dense Zariski open set. We use standard results on quivers
in the form of~\cite[Sections~2 and~3]{DW11}. We recall the conventions
since the order of the two arguments will be important.

For a finite acyclic quiver $Q$ with vertices $Q_0$ and arrows
$Q_1$, write $\operatorname{Rep}(Q,a)$ for the affine space of
arrow matrices on fixed vertex spaces of dimensions $a_x$.
A dimension vector $a$ is \defn{sincere} if $a_x>0$ for every $x$.
The group $\operatorname{GL}(a)=\prod_x\operatorname{GL}_{a_x}$
acts by changes of bases. The Euler form is
\[
     \langle a,b\rangle
       =\sum_x a_x b_x-\sum_{p:x\to y}a_x b_y .
\]
For representations $U,W$ of dimensions $a,b$ the differential
\begin{equation}\label{eq:diff}
 d(U,W):\bigoplus_x\operatorname{Hom}(U_x,W_x)
  \longrightarrow\bigoplus_{p:x\to y}\operatorname{Hom}(U_x,W_y),
 \qquad f\longmapsto(W_p f_x-f_yU_p)_p
\end{equation}
has kernel $\operatorname{Hom}_Q(U,W)$ and cokernel
$\operatorname{Ext}^1_Q(U,W)$. We omit the subscript $Q$ when
it is clear. The category is hereditary, so higher extensions
vanish. Write $U\perp W$ when both spaces are zero and $a\perp b$
when this holds for a general pair. A \defn{Schur root} is the
dimension of a representation with only scalar endomorphisms.
We call such a representation \defn{exceptional} if it also has
no self-extensions. For Schur roots, the real, isotropic and
strictly imaginary cases have Euler squares $1,0$ and $<0$,
respectively.

A \defn{weight} is an integral linear form $\xi$ on dimension
vectors. Our convention for the weight space
$\operatorname{SI}(Q,a)_\xi$ is
\[
          f(gU)=\prod_x(\det g_x)^{-\xi_x} f(U).
\]
A representation $U$ is \defn{semistable} for $\xi$ if
$\xi(a)=0$ and $\xi(\dim R)\le0$ for every subrepresentation $R$.
It is \defn{stable} if the inequality is strict for every nonzero
proper $R$. We also write $\xi(R)$ for $\xi(\dim R)$.
By King's criterion~\cite[Prop.~3.1]{King94}, applied with
weight $-\xi$ in his convention, $U$ is semistable if and only if
some $f\in\operatorname{SI}(Q,a)_{n\xi}$ with $n>0$ satisfies $f(U)\ne0$.
A weight is \defn{effective} if the semistable set is nonempty.
The semistable representations of weight zero form an abelian
category with stable objects as its simples. We call a dimension
vector stable when a general representation of that dimension is
stable for the given weight. Points of the
projective quotient are determined by the direct sum of the
stable factors. When the stable set is nonempty, the quotient
has dimension $1-\langle a,a\rangle$, by the orbit dimension formula.

If $\langle a,b\rangle=0$, the matrix in~\eqref{eq:diff} is
square. Its determinant $F(U,W)$ is a semi-invariant of weights
\[
      \sigma=-\langle-,b\rangle\quad\text{on }U,\qquad
      \theta=\langle a,-\rangle\quad\text{on }W .
\]
The determinantal spanning theorem and reciprocity give
\begin{equation}\label{eq:reciprocity}
  a\circ b
    :=\dim\operatorname{SI}(Q,a)_\sigma
     =\dim\operatorname{SI}(Q,b)_\theta .
\end{equation}
Varying either argument of $F$ spans the indicated weight space
in the other. In particular $a\circ b>0$ if and only if $a\perp b$.
On a sincere dimension vector every effective weight is of the
indicated form for a nonnegative integral vector in the other
argument. These facts, including saturation of the weight semigroup,
are recalled in~\cite[Section~2]{DW11}. If $a\circ b>0$, a general
representation of dimension $a+b$ has exactly $a\circ b$
subrepresentations of dimension $a$~\cite[Thm.~2.10]{DW11}.
By Schofield's criterion~\cite[Thm.~5.4]{Sch92}, the generic
dimension $\operatorname{ext}(a,b)$ of $\operatorname{Ext}^1(U,W)$
is zero precisely when $\langle a,b'\rangle\ge0$ for every
quotient dimension $b'$ of a general $W$.

We will use repeatedly that the incidence recording a subrepresentation
of a fixed dimension is smooth and irreducible. Over a choice of the
vertex subspaces it is the vector space of block triangular arrow
matrices. At a subrepresentation $R\subset U$ the kernel and cokernel
of the differential of the projection forgetting $R$ are, respectively,
$\operatorname{Hom}(R,U/R)$ and $\operatorname{Ext}^1(R,U/R)$.
This follows by varying the subspaces as graphs and using~\eqref{eq:diff}
on the forbidden blocks. The fiber over $U$ is the \defn{quiver
Grassmannian} of subrepresentations of that dimension. Thus for
general $U$ these Grassmannians are smooth and
$\operatorname{Ext}^1(R,U/R)=0$ for \emph{every} $R\subset U$,
by generic smoothness and finiteness of the possible dimensions.

\subsection{Removing the Horn equalities}\label{sec:reduction}

For a triple $\lambda=(\lambda^{(1)},\lambda^{(2)},\lambda^{(3)})$
of partitions in $r$ rows with $\sum_i|\lambda^{(i)}|=rt$, let
$c(\lambda)$ be the coefficient of $s_{(t^r)}$ in the product of
the three Schur functions. This includes $c^\nu_{\lambda,\mu}$ by
taking the third partition to be the complement of $\nu$ in the
rectangle. We call $r$ the \defn{rank}. Write $c_{p,q}(\lambda)$
for the coefficient after repeating each row $p$ times and
multiplying its length by $q$. Our stretching polynomial is $c_{1,N}(\lambda)$. We may
assume $c(\lambda)>0$, so each diagram fits the target rectangle.

Subtracting the last part of each partition from all its parts
amounts to a determinant twist, so preserves every $c_{p,q}$ after
adjusting $t$. We call the resulting triple \defn{normalized}.
For a normalized triple put
\[
 w_i=\lambda^{(i)}_1,\qquad s=\sum_i w_i-t.
\]
Taking complements in the individual $r\times w_i$ rectangles gives
a triple $\lambda^\vee$ with $t$ replaced by $s$. This operation
preserves all $c_{p,q}$ by duality. Transposing all three diagrams
and the target rectangle interchanges $p$ and $q$, by the involution
on symmetric functions sending $s_\rho$ to $s_{\rho^{\mathsf T}}$.
In particular, writing $D\lambda=(\lambda^\vee)^{\mathsf T}$, we get
\begin{equation}\label{eq:biduality}
 c_{p,q}(\lambda^\vee)=c_{p,q}(\lambda),\qquad
 c_{p,q}(D\lambda)=c_{p,q}(\lambda^{\mathsf T})=c_{q,p}(\lambda).
\end{equation}

Recall that a subset $I=\{i_1<\cdots<i_d\}$ of $\{1,\ldots,r\}$
indexes the Schubert condition $\dim(V\cap F_{i_j})\ge j$ on
$\operatorname{Gr}(d,r)$, with partition $(r-d+j-i_j)_{j=1}^d$.
For $0<d<r$ and three such conditions of intersection number one,
the corresponding Horn inequality is
\[
         \sum_{a=1}^3\sum_{j\in I_a}\lambda_j^{(a)}\le dt .
\]
These inequalities characterize positivity for our triples
\cite{KT99,KTW04,DW11}. Call $\lambda$ \defn{strict} if all of
them are strict. This allows repeated parts. Taking annihilators
permutes the conditions, replacing each index set by the reversal
of its complement. Thus $\lambda^\vee$ is strict whenever $\lambda$
is. For $r>1$ the inequalities with $d=1$ for both triples give
$t,s\ge\max_i w_i$ when $c(\lambda)>0$, with strict inequalities
when $\lambda$ is strict. Hence in the strict case
$\lambda^{\mathsf T}$ and $D\lambda$ are normalized triples of
ranks $t$ and $s$, respectively.

Write $m_{i,1},\ldots,m_{i,l_i}$ for the multiplicities of the
distinct parts of $\lambda^{(i)}$ in decreasing order, including zero.

\begin{lemma}[Factorization in both orientations]\label{lem:two-strict}
Every nonzero stretching polynomial is a possibly empty product of
nonconstant stretching polynomials attached to normalized triples
$\lambda$ for which
\[
  \lambda,\qquad \lambda^\vee,\qquad
  \lambda^{\mathsf T},\qquad D\lambda
\]
are all strict and
\begin{equation}\label{eq:end-blocks}
       \sum_i m_{i,1}\le r,\qquad \sum_i m_{i,l_i}\le r.
\end{equation}
\end{lemma}

\begin{proof}
Induct lexicographically on $(r,\sum_i w_i)$. Discard factors of
value one by Fulton's theorem. Thus we may assume $c(\lambda)>1$,
so $r>1$ and every partition is nonzero.

If a Horn inequality is an equality, the factorization theorem
\cite[Thm.~7.14]{DW11} splits $c(\lambda)$ into two coefficients
on the subsequences indexed by the $I_a$ and their complements.
This works simultaneously for every $c_{p,q}$. Indeed, repeating each
letter of the binary words indexing the subsets $p$ times replaces
each box of the indexing partitions by a $p\times p$ square. Their
intersection number stays one by Fulton's theorem applied in both
directions. Both sides of the Horn equality scale by $pq$, and the
two subsequences undergo precisely the required dilations. Both
factors have smaller rank, so we may normalize and apply induction.

We may now assume that $\lambda$ and $\lambda^\vee$ are strict.
If either transpose has a Horn equality, factor it as above and
transpose the two factors back. By~\eqref{eq:biduality} this gives
a factorization in the original stretching direction. Each factor
still has rank $r$, but its total width has decreased. Indeed,
before transposing back we chose subsequences of the three column
lists, whose numbers of positive entries were $w_1,w_2,w_3$.
Each factor omits a positive entry since the other has positive
total size. Normalizing can only decrease widths further.

Finally, if all four triples are strict, $D^2\lambda$ is normalized
and has the original stretching polynomial. The widths of $D\lambda$
are $r-m_{i,1}$, and its target rectangle has width $r$. Hence
\[
       \operatorname{rank}(D^2\lambda)
         =\sum_i(r-m_{i,1})-r=2r-\sum_i m_{i,1}.
\]
If the first inequality in~\eqref{eq:end-blocks} fails, apply
induction to $D^2\lambda$. If the second fails, do the same with
$D^2(\lambda^\vee)$, since complementing reverses the blocks.
\end{proof}

\subsection{The two flag quivers}

Assume $c(\lambda)=k>1$ and $\lambda,D\lambda$ are strict.
Write $a_{i,j}$ for the gap between the $j$th and $(j+1)$st
distinct parts of $\lambda^{(i)}$. Take a star with center $0$
and three arms directed toward it, with vertices $(i,j)$ for
$1\le j<l_i$ numbered from the tips. Define
\[
 \alpha_0=r,\quad \alpha_{i,j}=\sum_{u\le j}m_{i,u},\qquad
 \beta_0=s,\quad \beta_{i,j}=\sum_{u\le j}a_{i,u}.
\]
The Euler form gives, with central coordinates written last,
\begin{equation}\label{eq:two-weights}
 \theta=\langle\beta,-\rangle=(a_{i,j},-t),\qquad
 \eta=-\langle-,\alpha\rangle=(m_{i,j+1},-r).
\end{equation}
These are the flag data for $\lambda$ and $D\lambda$,
respectively. Indeed the blocks of $(D\lambda)^{(i)}$ have sizes
$a_{i,1},\ldots,a_{i,l_i-1},s-w_i$ and gaps $m_{i,j+1}$.
The flag realization~\cite[Section~7.1]{DW11} and reciprocity give
\[
 c_{p,q}(\lambda)=(q\beta)\circ(p\alpha)
    =\dim\operatorname{SI}(Q,p\alpha)_{q\theta}
    =\dim\operatorname{SI}(Q,q\beta)_{p\eta}.
\]
Indeed, on the open set of injective arrow maps, quotienting by
changes of bases on the arms gives three partial flags in the
central space. The arm weights are exponents of dual determinants
of the flag subspaces, so give the consecutive gaps by Borel--Weil.
The central weight removes the determinant character. Sections
extend since the dimensions increase strictly toward the center,
making the complement of this open set of codimension at least two.

\begin{lemma}[The stable and binomial cases]\label{lem:strict-stable}
Suppose $c(\lambda)=k>1$ and $\lambda,D\lambda$ are strict. If
$\alpha,\beta$ both have negative Euler squares, they are stable
for $\theta,\eta$, respectively. Otherwise
\[
 c_{1,N}(\lambda)=\binom{u+Nv}{u}
       \qquad\text{or}\qquad
 c_{1,N}(\lambda)=\binom{Nu+v}{v}
\]
for some $u,v\ge1$ with $\binom{u+v}{u}=k$.
\end{lemma}

\begin{proof}
Write $\alpha=u\delta$ with $\delta$ indivisible. Strictness makes
every nearby rational weight $\xi$ with $\xi(\alpha)=0$ effective
on $\alpha$, after clearing denominators. Indeed, its arm entries
remain positive and the resulting triple still satisfies all Horn
inequalities. The same weight is effective on $\delta$, since
dividing all block sizes by $u$ amounts after transposition to
dividing all parts by $u$, so saturation applies.

For every subdimension $\gamma$ occurring in a general
representation of dimension $\delta$ we therefore have
$\xi(\gamma)\le0$ throughout this neighborhood. Equality at
$\theta$ forces $\gamma$ proportional to $\delta$, hence zero
or $\delta$. This proves $\theta$-stability of $\delta$.

By~\cite[Prop.~3.13]{DW11} every positive multiple of $\delta$
is stable if $\langle\delta,\delta\rangle<0$. Otherwise the stable
factors of a general representation of dimension $p\delta$ are
$p$ copies of the dimension vector $\delta$. In this case
\cite[Thm.~3.16]{DW11}, applied to the primitive weight on the
ray through $\theta$, gives
\[
 \operatorname{SI}(Q,p\delta)_{q\theta}
   \simeq\operatorname{Sym}^p\!\bigl(\operatorname{SI}(Q,\delta)_{q\theta}\bigr).
\]
The dimension inside the symmetric power is a stretching polynomial
in $q$ by the flag description. Its degree is the dimension
$1-\langle\delta,\delta\rangle$ of the quotient, by taking a
Veronese subring generated in degree one. Degree zero would give
$k=1$. Thus it is $1+qv$ for some integer $v\ge1$. Taking
$(p,q)=(u,N)$ gives the first binomial. The same argument for
$\beta$ and $\eta$, using strictness of $D\lambda$ and taking
$(p,q)=(Nu,1)$, gives the second.
\end{proof}

\begin{lemma}[The four orientations]\label{lem:iterating}
Suppose a factor in Lemma~\ref{lem:two-strict} is in the stable
case of Lemma~\ref{lem:strict-stable}. Each of the four triples
in Lemma~\ref{lem:two-strict}, possibly after taking its complement,
is again in the stable case. For each triple the sum of the squares
of all block sizes is strictly less than the square of its rank.
\end{lemma}

\begin{proof}
For a triple $\rho$ let $e(\rho)$ be the sum of the squared block
sizes minus the squared rank. Expanding successive differences on
each arm gives
\[
 e(\lambda)=2\langle\alpha,\alpha\rangle,\qquad
 e(D\lambda)=2\langle\beta,\beta\rangle.
\]
Both are negative. Complementing reverses blocks, and in the two
transposes the internal gaps agree up to reversal. Thus
\[
 e(\lambda^{\mathsf T})-e(D\lambda)
   =\sum_i\bigl((t-w_i)^2-(s-w_i)^2\bigr)-t^2+s^2
   =2(t-s)\Bigl(t+s-\sum_i w_i\Bigr)=0.
\]
This proves the bound for all four triples. For
$\rho=\lambda,\lambda^\vee$, both $\rho$ and $D\rho$ are strict
with negative values of $e$, so Lemma~\ref{lem:strict-stable}
applies to $\rho$. It also applies to $(\rho^{\mathsf T})^\vee$,
since $D((\rho^{\mathsf T})^\vee)=\rho$.
\end{proof}

\section{The determinantal sheaf}\label{sec:sheaves}

For an arbitrary acyclic quiver, consider the map sending $U$ to
the projective class of its determinant $F(U,-)$. We will show
that when $F$ has only one irreducible factor involving both
variables, every rational curve in a fiber through a general
stable $U$ comes from changes of bases at its general points. We first recover $U$ from the cokernel of the
matrix defining $F$. We then study this sheaf in codimension one
on its support, where the key issue is how the branches at a node
are glued.

\subsection{Recovering a representation from its determinantal sheaf}
\label{sec:recover}

Let $Q$ be a finite acyclic quiver and $a\perp b$, with $b$ sincere.
Put
\[
  \theta=\langle a,-\rangle,\qquad
  \sigma=-\langle-,b\rangle,\qquad
  B=\operatorname{Rep}(Q,b),\qquad G=\operatorname{GL}(b).
\]
Write $X\subset B$ for the $\theta$-semistable locus. On $X$ we use
the $G$-equivariant bundles $P_i$ whose fibers are the vertex spaces
of the varying representation $W$. For a fixed representation $U$
write
\[
  \mathcal E_U=\operatorname{coker}\left(
    \bigoplus_i U_i^*\otimes P_i
      \xrightarrow{d(U,W)}
    \bigoplus_{h:i\to j} U_i^*\otimes P_j\right).
\]
The fiber at $W$ is $\operatorname{Ext}^1(U,W)$.

\begin{proposition}[Recovery from the cokernel]\label{prop:recover}
Assume $a\circ b>1$. If $U,V$ have dimension $a$, are
$\sigma$-stable, and each is perpendicular to a general $W$ of
dimension $b$, then the natural map
\[
   \operatorname{Hom}_Q(U,V)
       \longrightarrow
   \operatorname{Hom}_{G}(\mathcal E_V,\mathcal E_U)
\]
is an isomorphism. In particular, an equivariant isomorphism of the
two sheaves implies $U\simeq V$.
\end{proposition}

\begin{proof}
\noindent\emph{When the unstable locus has codimension at least two.}
In this case $U,V$ can have any dimensions, provided each is
perpendicular to a general $W$.

The two facts about the bundles $P_i$ that we need are
\begin{equation}\label{eq:tautological}
  \operatorname{Hom}_G(P_i,P_j)=\mathbb C Q(i,j),\qquad
  H^1(X,P_i^*\otimes P_j)^G=0,
\end{equation}
where the right side of the first equality denotes the space
spanned by paths from $i$ to $j$. For that equality, extend a map
across the complement of $X$ by normality. Equivariance under the
scalar matrices at the vertices forces each monomial in the arrow
entries to have the multidegree of a path from $i$ to $j$, by
acyclicity. The only equivariant contraction along such a path,
up to scalars, is composition. All these maps are nonzero since
$b$ is sincere, and distinct paths have distinct multidegrees.

For the vanishing, we give a two-block version of the weight
argument in~\cite{BBFPR25,BP26}. For $R\ne0$ put
$\mu(R)=\theta(R)/\sum_x\dim R_x$. Every unstable $W$ has a
unique largest subrepresentation $R$ of maximal slope. Indeed,
the sum of two such subrepresentations has maximal slope, by
considering their intersection. Every nonzero subobject of
$T=W/R$ has strictly smaller slope, by lifting to $W$. Thus
$\operatorname{Hom}(R,T)=0$ since each nonzero quotient of $R$
has slope at least $\mu(R)$.

Stratify by $\dim R$, removing the strata in decreasing order of
slope and then of total dimension. Each is closed in the remaining
open set, by properness of the subrepresentation incidence.
There the incidence of this dimension maps isomorphically onto
the stratum. Indeed it is proper with singleton fibers, reduced
since their tangent spaces are $\operatorname{Hom}(R,T)=0$.
Hence it is finite and the map on structure sheaves is surjective
by Nakayama's lemma.
Thus each stratum is smooth with normal space
$\operatorname{Ext}^1(R,T)$ by Section~\ref{sec:reductions}.
The same stratum contains all extensions with fixed $R,T$,
including the split one, by the slope inequalities above.

Write $N$ for its normal bundle, of rank $c\ge2$, and set
$E=P_i^*\otimes P_j$. Local cohomology sheaves with support on
this stratum vanish below degree $c$. In degree $c$ the filtration
by pole order has quotients
\[
 E\otimes\det N\otimes\operatorname{Sym}^m N\qquad(m\ge0)
\]
by the Koszul resolution and successive powers of the ideal.
These bundles have no invariant sections. Indeed scaling $R$ by
$z$ contracts the affine space of extension blocks to the split
point as $z\to0$. There $N$ has weight $-1$, and all weights
of $E$ are at most one. Thus the fiber weights are at most
$1-c-m<0$, whereas the extension blocks have weight one.
Every Taylor coefficient of an equivariant section vanishes.
It follows that degree-two local cohomology has no invariants
even for $c=2$. Localization, reductivity of $G$ and affineness
of $B$ give the vanishing in~\eqref{eq:tautological}.

The presentation of $\mathcal E_U$ is a resolution since its
differential is generically invertible. By~\eqref{eq:tautological},
any equivariant map of cokernels lifts to a chain map, unique up
to homotopy. Indeed the obstruction to lifting on the degree-zero
terms lies in a sum of the vanishing groups above, and the lift
on the kernels is then forced. The first identity identifies
$P_i$ contravariantly with the projective $\mathbb C Qe_i$.
The two-term complex for $U$ becomes its standard projective
resolution
\[
  \bigoplus_{h:i\to j} U_i\otimes \mathbb C Q e_j
   \longrightarrow \bigoplus_i U_i\otimes\mathbb C Q e_i
   \longrightarrow U\longrightarrow 0 .
\]
The usual comparison of projective resolutions proves the claim.

\smallskip
\noindent\emph{Removing unstable divisors.}
Let $f_1,\ldots,f_d$ define the divisorial components of
$B\setminus X$. These irreducible equations are
semi-invariants since $G$ is connected. Put
$B^\circ=B\setminus V(f_1\cdots f_d)$. We first observe that
\begin{equation}\label{eq:extension-sections}
   \mathbb C[B^\circ]_{n\theta}=\mathbb C[B]_{n\theta}
                 \qquad(n\ge0).
\end{equation}
For each $i$ there is a positive minimum $\epsilon_i$ of
$\operatorname{ord}_{f_i}(s)/m$ over all nonzero sections of
weight $m\theta$, $m>0$. Indeed, the graded semi-invariant ring
for $\theta$ is finitely generated, and each homogeneous generator
of positive degree vanishes on every such divisor. The minimum
is attained by one of the generators. If $h$ is a nonzero section
on $B^\circ$ of weight $n\theta$, choose $s$ attaining the minimum
for $i$. For $L$ large the product $s^L h$ extends across every
divisor. Applying the minimum to this product gives
$\operatorname{ord}_{f_i}(h)\ge n\epsilon_i$, proving
\eqref{eq:extension-sections}. In particular any product of the
$f_i$ spans its entire weight space, since dividing by it gives
an invariant on $B^\circ$ and the invariants on $B$ are constant.

By the determinantal description of semi-invariants and sincerity
of $b$, write the weight of $f_i$ as $\langle d_i,-\rangle$ for
a dimension vector $d_i$. The determinant of a general
representation $D_i$ of dimension $d_i$ is a nonzero multiple
of $f_i$. Thus $D_i$ is $\sigma$-semistable, and in fact stable. Otherwise
a proper nonzero subrepresentation of weight zero would factor
that determinant into two nonconstant factors. Both weights are
nontrivial by sincerity and nonsingularity of the Euler form.

We claim that the $D_i$ are exceptional and can be ordered so
that $D_i\perp D_j$ for $i<j$. Put $p=\sum_i d_i$. Since $\prod_i f_i$
spans its weight space, $p\circ b=1$. By~\cite[Thm.~2.22]{DW11},
$p\circ(nb)=1$ for all $n>0$. By reciprocity the $\sigma$-semistable
quotient in dimension $p$ is a point represented by $\bigoplus_i D_i$.
Thus a general representation has a filtration with these factors.
Fix an order occurring generically, starting at the bottom.
The incidence of such filtrations has dimension
\[
 \dim\operatorname{Rep}(Q,p)+\sum_{i<j}\langle d_i,d_j\rangle
                    -\sum_i\dim\operatorname{Ext}^1(D_i,D_i).
\]
Indeed the flags contribute $\sum_{i<j}\sum_x(d_i)_x(d_j)_x$,
the forbidden blocks cost $\sum_{i<j}\sum_{x\to y}(d_i)_x(d_j)_y$,
and the diagonal blocks must belong to the orbits of the $D_i$.
Since distinct $D_i$ are nonisomorphic stable objects of the same
weight, $\operatorname{Hom}(D_i,D_j)=0$ for $i\ne j$. All correction
terms are therefore nonpositive, and dominance forces each to vanish.

Apply the perpendicular category theorem~\cite[Thm.~2.27]{DW11}
successively to $D_1,\ldots,D_d$. At step $j$, the object $D_j$
belongs to every earlier $D_i^\perp$ since $D_i\perp D_j$ for
$i<j$. Thus the full subcategory
\[
   \mathcal C=\bigcap_{i=1}^d D_i^\perp
\]
is equivalent to the representations of an acyclic quiver $Q'$
with $|Q_0|-d$ vertices. It is closed under kernels, cokernels
and extensions. Its objects of dimension $b$ are exactly the
points of $B^\circ$. They have a common dimension vector $b'$
in $Q'$, and the equivalence gives an isomorphism of quotient stacks
\begin{equation}\label{eq:perp-stack}
 [B^\circ/G]\simeq
 [\operatorname{Rep}(Q',b')/\operatorname{GL}(b')].
\end{equation}
Here are details for families. Let $R_j$ be the objects of
$\mathcal C$ corresponding to the indecomposable projectives of
$Q'$. Since $\operatorname{Ext}^1_Q(R_j,W)=0$ on $B^\circ$,
the spaces $\operatorname{Hom}_Q(R_j,W)$ form vector bundles of
ranks $b'_j=\langle\dim R_j,b\rangle$ commuting with base change.
They give the family on the right. The inverse construction uses
the standard projective presentation on $Q'$, replacing each
projective by $R_j$. Its first map is fiberwise injective and its
cokernel is the desired family. The evaluation maps giving the
equivalence are isomorphisms on fibers and therefore on families.

The vector $b'$ is sincere. Otherwise some $R_j$ would be
perpendicular to every $W$ in $B^\circ$. Its determinant, a unit
there, must be a scalar times a product of powers of the $f_i$.
Comparing weights puts $\dim R_j$ in the span of the $d_i$.
This is impossible since $D_i\perp R_j$ for all $i$ and the matrix
$(\langle d_i,d_j\rangle)_{ij}$ is triangular with diagonal one.

The line of weight $\theta$ corresponds under~\eqref{eq:perp-stack}
to a character $\theta'$ of $\operatorname{GL}(b')$. Indeed every
line bundle on an affine space is trivial, and a linearization is
a unit on the product with the group, hence a character after
normalizing at the identity. By~\eqref{eq:extension-sections}
the semistable open set on the right corresponds to $X$.
Its complement has codimension at least two, since this can be
checked on smooth atlases.

\smallskip
\noindent\emph{Transporting the cokernel.}
Set $U_0=U$. For $i=1,\ldots,d$ take the universal extension
\[
   0\longrightarrow U_{i-1}\longrightarrow U_i
     \longrightarrow D_i\otimes
       \operatorname{Ext}^1(D_i,U_{i-1})\longrightarrow 0,
\]
whose class is the identity of the extension space. Initially
$\operatorname{Hom}(U,D_i)=\operatorname{Hom}(D_i,U)=0$
by stability, since $a\circ b>1$ and $d_i\circ b=1$.
The Hom vanishing between distinct $D_i$ ensures the same two
vanishings with $U_{i-1}$ in place of $U$. The connecting map for
$\operatorname{Hom}(D_i,-)$ is an isomorphism, so $U_i\in D_i^\perp$.
The ordering preserves all earlier perpendicularities. Consequently
$U_d$ belongs to $\mathcal C$.

These extensions preserve all homomorphisms between the objects
under consideration. Indeed, restriction gives
$\operatorname{Hom}(U_i,V_i)\simeq\operatorname{Hom}(U_{i-1},V_i)$
by $D_i\perp V_i$, and the latter space equals
$\operatorname{Hom}(U_{i-1},V_{i-1})$ by
$\operatorname{Hom}(U_{i-1},D_i)=0$. They also preserve the
determinantal sheaves on $B^\circ$. Applying the two-term quiver
differential to the short exact sequence gives a short exact
sequence of complexes in which the complex for $D_i$ is invertible.
Thus $\mathcal E_{U_i}\simeq\mathcal E_{U_{i-1}}$ there.
The sheaf for $U_d$ agrees under~\eqref{eq:perp-stack} with
the analogous sheaf for $Q'$. Indeed, compute it from the
projective presentation in $\mathcal C$ using the bundles
$\operatorname{Hom}(R_j,W)$ above, whose higher extensions vanish.
The same reasoning applies to $V$. The first part of the proof,
applied on the right of~\eqref{eq:perp-stack}, now proves the
proposition.
\end{proof}

\subsection{The singularities of the determinantal divisor}
\label{sec:nodal}

Keep the notation above and set $A=\operatorname{Rep}(Q,a)$,
$N=\dim A+\dim B$ and $k=a\circ b$. Write
\[
 F(U,W)=\det d(U,W),\qquad D_U=V(F(U,-))\cap X.
\]
An irreducible factor of $F$ is \emph{mixed} if it depends on both
arguments. For a morphism $f:U\to W$, write $S=\ker f$,
$I=\operatorname{im} f$, $T=\operatorname{coker} f$, with dimension
vectors $s,i,t$. We call $i$ the rank of $f$.

\begin{lemma}[Incidence of morphisms]\label{lem:rank-incidence}
The incidence of triples $(U,W,f)$ of fixed rank $i$ is smooth
and irreducible of dimension $N-\langle s,t\rangle$.
For general $U$ and any $W\in X$,
\begin{equation}\label{eq:cross-inequality}
  \langle\dim R,\dim P\rangle\ge0
  \qquad (R\subset U,\ P\text{ a quotient of }W).
\end{equation}
Consider an irreducible family of triples of fixed rank in
$A\times X$ with a marked morphism, dominating $A$ and with
image of codimension $c$ in $A\times B$.
If at a general pair in the image the allowed morphisms vary in
dimension $d$, then at a general triple
\begin{equation}\label{eq:rank-codim}
   d+\langle s,t\rangle+\dim\operatorname{Ext}^1(U,T)\le c.
\end{equation}
\end{lemma}

\begin{proof}
At each vertex choose a matrix of rank $i_x$. In adapted bases
the arrow maps have free diagonal blocks on $S,I,T$ and arbitrary
extension blocks from $I$ to $S$ and from $T$ to $I$.
We obtain a vector bundle over the product of the rank strata.
The base has dimension $\sum_x(a_xb_x-s_xt_x)$, and there are
$\sum_{x\to y}(a_x b_y-s_xt_y)$ independent arrow equations.
Thus the dimension for arbitrary $a,b$ is
$N+\langle a,b\rangle-\langle s,t\rangle$.
Here $\langle a,b\rangle=0$.

Each quotient $P'$ of $P$ satisfies $\langle a,\dim P'\rangle\ge0$
by semistability. Since a general representation of dimension
$\dim P$ has only quotient dimensions occurring in $P$, Schofield's
criterion gives $\operatorname{ext}(a,\dim P)=0$. Restricting to
$R$ gives~\eqref{eq:cross-inequality} by heredity.

Put $e=\dim\operatorname{Ext}^1(U,T)$ at a general triple. We
claim that the family has codimension at least $e$ in the rank
incidence. Adjoin bases of $T$ and project to
$A\times\operatorname{Rep}(Q,t)$. This projection is smooth over
general $U$. Indeed the incidence of kernels $S\subset U$ dominates
$A$ and is smooth over a dense open set by generic smoothness.
The remaining choices are a quotient map of vertex spaces onto
$T$, identifications of its kernels with $U/S$, and free extension
blocks. Adjoining bases adds equally many parameters to the family
and to the whole incidence.

Let $N'$ be the dimension of the target. At a general pair $(U,T)$
in the image of the family, mark a general morphism $U\to T$. This adds
$\langle a,t\rangle+e$ parameters. The resulting triples have
dimension at most
\[
 N'+\langle a,t\rangle-\langle\dim S',\dim T'\rangle
       \le N'+\langle a,t\rangle
\]
by the same rank count, where $S',T'$ are the new kernel and
cokernel. Here $S'\subset U$ and $T'$ is a quotient of $W$, so
\eqref{eq:cross-inequality} applies. The pairs thus have codimension
at least $e$, as claimed. Comparing dimensions now gives
$N-c+d\le N-\langle s,t\rangle-e$.
\end{proof}

We describe the differential used below. At a pair
$(U,W)$ set $H=\operatorname{Hom}(U,W)$ and
$L=\operatorname{Ext}^1(U,W)$. The derivative of the matrix
$d(U,W)$ induces a map
\[
 \mathcal P:T_{(U,W)}(A\times B)\longrightarrow
             \operatorname{Hom}_{\mathbb C}(H,L).
\]
It vanishes on tangent vectors to smooth strata of constant corank,
by elimination of an invertible minor. Its evaluation at $f\in H$
sends infinitesimal changes of $U,W$ to the pushforward and pullback
of their extension classes, with opposite signs. For variations of $U$ alone, the cokernel of this evaluation is
$\operatorname{Ext}^1(U,T)$, since $\operatorname{Ext}^1(U,U)$
surjects onto $\operatorname{Ext}^1(U,I)$ by heredity.
Dually, for variations of $W$ alone it is
$\operatorname{Ext}^1(S,W)$.

\begin{lemma}[Generic multiplicity one]\label{lem:mixed-ranks}
Every irreducible component of $F=0$ meeting $A\times X$ and
dominating $A$ is mixed and has multiplicity one.
At its general point $\dim\operatorname{Hom}(U,W)=1$. After marking a nonzero morphism $f$,
the triple $(U,W,f)$ is general in the incidence of its rank.
In particular this applies to every mixed component.
\end{lemma}

\begin{proof}
A mixed factor has positive degree in both arguments and its
zero set dominates both spaces. Thus it meets $A\times X$.
On any component in the statement mark a general morphism. In
\eqref{eq:rank-codim}, $c=1$ and $d=\dim\operatorname{Hom}(U,W)\ge1$.
Hence $d=1$, $\langle s,t\rangle=0$ and
$\operatorname{Ext}^1(U,T)=0$. The marked triple is general in its
incidence by equality of dimensions. The differential in the
$U$ variable is nonzero, proving both reducedness and dependence
on $U$. Dependence on $W$ follows from dominance over $A$.
\end{proof}

We record a useful consequence of the same incidence description.
For a general $W$, let $I$ be general in any irreducible component
of the quiver Grassmannian of subrepresentations of a fixed
dimension. Then $I$ and $W/I$ are independently general, after
choosing bases. Indeed in the total incidence their diagonal blocks
are free. Any proper closed invariant condition on the two blocks
cuts the total dimension, and therefore cannot contain a full
component over general $W$, by generic smoothness and the fiber
dimension theorem.

\begin{proposition}[Singularities in codimension one]\label{prop:nodal}
Suppose $k>1$ and a general $U$ is $\sigma$-stable.
Assume that $F$ has exactly one mixed factor.
For general $U$, the divisor $D_U$ is reduced. Every singularity
in codimension one on $D_U$ is an ordinary node in a transverse
surface, and $d(U,W)$ has corank two there.
\end{proposition}

\begin{proof}
We work first on the total divisor in $A\times X$ and only consider
strata dominating $A$. Generic smoothness then gives the corresponding
assertions in a general fiber. More explicitly, we may stratify the
divisor by smooth locally closed strata on which the relevant ranks
are constant, discard strata not dominating $A$, and require
the remaining projections to be smooth. The tangent space to the
fiber then surjects onto the normal space of each stratum.

By Lemma~\ref{lem:mixed-ranks} the divisor is reduced in
codimension one in the ambient space. We consider next a
codimension-two stratum of singular points.
By~\eqref{eq:rank-codim} applied to a general morphism,
$h=\dim\operatorname{Hom}(U,W)$ equals one or two.

\smallskip
\noindent\emph{Case $h=1$.}
At a singular point evaluation of $\mathcal P$ at a nonzero $f$
is zero, so $\dim\operatorname{Ext}^1(U,T)=1$.
Equation~\eqref{eq:rank-codim} with $d=1$ and $c=2$ gives
$\langle s,t\rangle=0$. The incidence of this rank with $f$
taken up to scalar is smooth of dimension $N-1$, by
Lemma~\ref{lem:rank-incidence}. On $h=1$ it is isomorphic to the
corresponding rank locus on the reduced divisor, since the kernel
line of $d(U,W)$ varies regularly. Thus the rank at our point is generic on a component.
By Lemma~\ref{lem:mixed-ranks} every component through this point
is mixed, and there is only one. Ranks can only drop under
specialization, so the rank
is constant on a neighborhood of our point in the divisor. This
proves smoothness there, a contradiction.

\smallskip
\noindent\emph{Case $h=2$.}
For a general $f$,~\eqref{eq:rank-codim} with $d=c=2$ gives
$\operatorname{Ext}^1(U,T)=0$. Thus evaluation at $f$ of
variations of $U$ alone is onto $L$. Since $\mathcal P$ vanishes
on the tangent space to our stratum, its image is a pencil of
two-by-two matrices, already obtained by varying $U$.

This pencil contains an invertible matrix. Indeed, two rank-one
generators of a singular pencil must have a common image or a
common kernel. Surjectivity at $f$ excludes a common image.
Marking a nonzero map on a common kernel line would give
$d=1$ and $\dim\operatorname{Ext}^1(U,T)=2$, contradicting
\eqref{eq:rank-codim} with $c=2$.

It remains to exclude a repeated root. In that case a change of
bases puts the pencil in the form
$\bigl(\begin{smallmatrix}x&y\\0&x\end{smallmatrix}\bigr)$,
by the Jordan normal form. Write $f,g$ for the column basis of
$H$ and $\eta,\psi$ for the row basis of $L^*$. We identify a
functional on $L$ with a tuple of reverse maps
$\psi_p:W_y\to U_x$ for $p:x\to y$ annihilating
$\operatorname{im}d(U,W)$ under the trace pairing. The entries of
the pencil are then the pairs of covectors
$(-\psi_p f_y,f_x\psi_p)_p$, and similarly for the other entries.
Hence
\[
 \psi_p f_y=0,\qquad f_x\psi_p=0,\qquad
 P_p:=\eta_p f_y=\psi_p g_y.
\]
The tuple $P$ is nonzero since variations of $U$ give the whole
pencil. But for $S=\ker f$, the first expression for $P_p$ kills
$S_y$ and the second takes values in $S_x$. Thus $P$ gives a
nonzero functional on $\operatorname{Ext}^1(S,U/S)$.
Indeed it annihilates the image of $d(S,U/S)$ since any family of
maps $S_x\to U_x/S_x$ lifts to endomorphisms of $U_x$, and $P$
annihilates the tangent space to the change-of-basis orbit.
This contradicts $\operatorname{Ext}^1(S,U/S)=0$ for general
$U$, as observed in Section~\ref{sec:reductions}.

The first nonzero term of the transverse equation is therefore
a product of two distinct linear forms, as follows by eliminating
an invertible minor of $d$. This is the ordinary node asserted in
the proposition.
\end{proof}

\subsection{Lines on which the determinant is constant}

\begin{lemma}[Rational families with a fixed determinant]\label{lem:constant-lines}
Under the hypotheses of Proposition~\ref{prop:nodal}, $D_U$ is
irreducible for a general $U$. There is a dense open subset of $A$
such that if $U$ lies in this subset and a rational family of
representations through $U$ has constant projective determinant
$[F(U,-)]$, then a general member of the family is isomorphic to $U$.
\end{lemma}

\begin{proof}
Restrict to a dense open subset on which the conclusions of
Proposition~\ref{prop:nodal} hold and $U$ is stable and perpendicular
to a general $W$. The sheaf $\mathcal E_U$ is supported on $D=D_U$
and has rank one on every component. It is a maximal
Cohen--Macaulay module there, by its length-one resolution on $X$
and the adjugate identity. In particular, it is torsion-free and
satisfies Serre's condition $S_2$.

Let $\nu:\widetilde D\to D$ be the normalization. We claim that
$\mathcal E_U$ is the direct image of a rank-one reflexive sheaf
on $\widetilde D$. The only check in codimension one is at a node.
After completion and extension of the residue field to split the
branches, the local ring is
$R=K[[x,y]]/(xy)$, with normalization
$\overline R=K[[x]]\oplus K[[y]]$. The module has two generators
minimally, since the presenting matrix has corank two. After
separate rescalings in the two fraction fields it is a submodule
of $\overline R$ projecting onto both summands. It then contains
$xK[[x]]\oplus yK[[y]]$. Modulo this conductor it is either a line
projecting onto each coordinate, in which case it is free over $R$,
or the whole two-dimensional space. Only the latter is possible.
Thus the natural action of the normalization on the generic
fibers preserves the module. This inclusion can be checked after
the faithfully flat local extensions just used.

The action extends uniquely across codimension at least two by
$S_2$. This proves the claim, since the corresponding module on the
normalization is again torsion-free and $S_2$. For the latter
assertion one can use the extension property for sections across
closed subsets of codimension at least two, preserved under a
finite birational morphism. The action is equivariant by uniqueness.
If $D$ had several components, their normalized direct images
would yield a nontrivial equivariant decomposition of $\mathcal E_U$,
since the connected group $G$ preserves the components. This
contradicts Proposition~\ref{prop:recover} and stability of $U$.
The divisor is nonempty, since otherwise the same proposition would
give $\operatorname{End}(U)=0$.

Now let a family over an open set $C\subset\mathbb A^1$ pass
through $U$ at $t_0$. Shrink $C$ about $t_0$ so that the family
stays in the chosen open subset of $A$. Its determinant cuts out
$D\times C$. The same presentation gives a maximal
Cohen--Macaulay sheaf on this product, and the preceding argument
in codimension one gives a rank-one reflexive sheaf $\mathcal L$
on $\widetilde D\times C$ whose direct image is the family.
Indeed the only codimension-one points above the singular locus
come from the generic points of the nodal strata times $C$.
Taking the cokernel and taking finite direct image both commute
with restriction to a fiber. Thus each fiber is the direct image
of $\mathcal L$ restricted to that fiber.

Every rank-one reflexive sheaf on $\widetilde D\times C$ is pulled
back from $\widetilde D$. To see this using Weil divisors, restrict
a representing divisor to the generic fiber over $\widetilde D$.
There it is principal, since this fiber is an open subset of the
affine line over the function field. Subtracting the corresponding
principal divisor leaves only divisors pulled back from
$\widetilde D$. This proves the assertion including at $t_0$.

The isomorphism is equivariant. Choose it to restrict to the
identity at $t_0$ and compare the two linearizations. Their ratio
is a unit on $G\times\widetilde D\times C$, first off codimension
two and then everywhere by normality. Over the function field
of $G\times\widetilde D$ this unit has the form
$c\prod_{\alpha\notin C}(t-\alpha)^{n_\alpha}$. Its value at $t_0$
is one, so $c$ is constant. Its restriction to the identity of
$G$ is also one, so all exponents vanish. Taking finite direct
images and applying Proposition~\ref{prop:recover} proves the lemma.
\end{proof}

\section{The unique mixed factor}\label{sec:mixed}

\begin{theorem}[Uniqueness of the mixed factor]\label{thm:mixed}
Let $Q$ be an inward flag quiver and $a,b$ sincere with $a\perp b$
and $a\circ b>1$. Suppose the entries of $b$ increase strictly
along each arm up to the center, and $b$ is stable for
$\langle a,-\rangle$. Then $F(U,W)$ has exactly one mixed factor.
\end{theorem}

Write
\begin{equation}\label{eq:globalfactors}
   F(U,W)=D(W)E(U)\prod_{l=1}^h H_l(U,W),
\end{equation}
with $H_l$ the distinct mixed factors, each simple by
Lemma~\ref{lem:mixed-ranks}. We have $h\ge1$ by reciprocity.
We will split $U$ into summands and color each moving summand
by the factor $H_l$ to which it contributes. Turning on the
off-diagonal blocks gives a directed graph on these summands.
The key is that every directed cycle must be monochromatic.
If $h>1$, a cut in this graph will yield a subrepresentation
contradicting stability of $W$.

\subsection{A direct sum and its colors}

All factors are semi-invariants since the groups of base changes
are connected. We write their weights on $W$ as $\langle x,-\rangle$
and on $U$ as $-\langle-,y\rangle$, with $x,y$ dimension vectors
by sincerity. For $x\ne0$, its support $S$ is closed under
successors. Indeed the arm coordinates of the weight are nonnegative,
since the simple at each arm vertex is a quotient of $W$.
Hence $x$ increases weakly up to the last vertex before the center.
Also $\langle x,b\rangle=0$ gives
$x_0b_0=\sum_{v\to w}x_v(b_w-b_v)>0$.
Thus for $\dim X=x$ the matrix $d(X,W)$ involves only $W|_S$.
We may use reciprocity and the description of weights on this
subquiver, where $x$ is sincere.

\begin{lemma}[A direct sum specialization]\label{lem:allocation}
There is a decomposition $a=p+\sum_{i=1}^m x_i$ into vectors
perpendicular to $b$ with the following properties. For general
$P$ of dimension $p$ we have $F(P,W)\doteq D(W)$, where $\doteq$
denotes equality up to nonzero scalar. For each $i$,
\[
    F(X_i,W)=R_i(X_i)g_i(X_i,W),\qquad \dim X_i=x_i,
\]
with $g_i$ irreducible and mixed. At $U=P\oplus\bigoplus_i X_i$
each $g_i$ divides precisely one specialized $H_l$, and every
$H_l$ receives at least one $g_i$. Write $l(i)$ for this color.
\end{lemma}

\begin{proof}
Take $p$ from the weight of $D$. Every section of the weight of
$F$ on $W$ is divisible by $D$, since the determinants span.
Replacing $D$ in~\eqref{eq:globalfactors} by any section of its
own weight therefore gives a replacement divisible by $D$.
The quotient is invariant and hence constant. This proves the
assertion for $P$, allowing $p=0$.

Start with the vectors $x$ from the $W$-weights of the $H_l$.
Each satisfies $x\perp b$, and the sections of its weight have no
common factor by irreducibility of $H_l$. Thus $F(X,W)$ has no
factor in $W$ alone. If it has several mixed factors, split $x$
again using their $W$-weights. This procedure terminates since
each split decreases the size of each summand. At the resulting
direct sum, cancel $D$ in~\eqref{eq:globalfactors}. The remaining
factors involving $W$ are precisely the $g_i$, distinct by the
independent variables $X_i$. Each specialized $H_l$ must receive
at least one since its $W$-weight is nonzero.
\end{proof}

\subsection{Choosing components independently}\label{sec:monodromy}

For general $W$, call the irreducible factors of $g_i(-,W)$ up to
scalar its \emph{components}. There are $n_i$ distinct components
of equal degree, permuted transitively by monodromy. Indeed, over
the function field of $W$ the polynomial is irreducible by Gauss's
lemma. Over an algebraic closure its factors are therefore distinct
and conjugate. All forms are homogeneous since scaling every arrow
on an inward star is a change of bases.

We use the component covering wherever the form is nonzero and
splits into $n_i$ distinct irreducibles of this degree. This is
an open set. In fact multiplication of $n_i$ projective forms
of the given degree is proper, so its image contains every
nonzero specialization. The locus of repeated or reducible factors
also has closed image. On the remaining locus the unordered
factorization varies continuously by properness and uniqueness,
and ordering distinct factors gives a finite covering. These
coverings are algebraic, and transitivity is unchanged by passage
to a smaller nonempty Zariski open set.

\begin{lemma}[Independent choices]\label{lem:monodromy}
If $l(i)\ne l(j)$, monodromy is transitive on pairs of components
for $i$ and $j$.
\end{lemma}

\begin{proof}
It suffices to treat $n_i,n_j>1$. First fix $i$ and work on the
support of $x=x_i$. We claim that the components are
\[
                F(X_i,Y_1),\ldots,F(X_i,Y_{n_i})
\]
for independent general representations of a single dimension $y$.

Take the stable factors of a general $W|_S$ for $\langle x,-\rangle$.
They are independently general, since in the incidence of a
filtration occurring generically the diagonal blocks are free.
Their determinants multiply to $F(X_i,W)$. Each component has two
intrinsic labels, namely the dimension of its contributing stable
factor and the mixed factor in the two-variable determinant for
that dimension. These are well defined by simplicity of the
components and uniqueness of the unordered stable factors.
The labels are constructible on the cover, since they can be
tested by the existence of a stable filtration and divisibility
of polynomials. After shrinking the base they are locally constant.
By transitivity both labels are constant. Thus just one dimension
$y$ contributes, and $F(X_i,Y)$ in dimension $y$ has a single
mixed factor. For general stable $Y$ this factor stays irreducible
in $X_i$ by Lemma~\ref{lem:constant-lines} on the opposite quiver.
Indeed $x$ is sincere on $S$, and $x\circ y>1$ because the mixed
factor varies projectively. Every component meets the semistable locus, since the
mixed divisor dominates the $X_i$ space and its components over
general $Y$ are conjugate.

Consequently $y$ occurs $n_i>1$ times. It is isotropic, since a
real root gives an open orbit and a strictly imaginary stable
root cannot repeat~\cite[Prop.~3.15(b)]{DW11}.
Moreover $F(X_i,Y)$ has no factor in $X_i$ alone. Such a factor
and the residual determinant would split $y=y'+y''$ by their
weights, with $x\perp y'$, $x\perp y''$ and $x\circ y''>1$.
Taking direct sums of general representations of these dimensions
and varying the second would give projectively varying determinants
on the strictly semistable part of the quotient in dimension $y$.
This is impossible since that part is a proper closed subset of
an irreducible curve. This proves the claim.

Now put $H_0=E$ and write $-\langle-,b_l\rangle$ for the $U$-weight
of $H_l$. Thus $b=\sum_{l=0}^h b_l$. At the direct sum in
Lemma~\ref{lem:allocation}, the part of $H_l$ involving $X_i$ is
\[
   P_{il}(X_i)\, g_i(X_i,W)^{[l=c]},\qquad c=l(i),
\]
by unique factorization, where $\prod_l P_{il}\doteq R_i$.
Independent changes of bases on $X_i$ show that this part has
weight $-\langle-,b_l\rangle$ restricted to $S$. In particular
$x_i\perp b_l$. Each $P_{il}$ spans its weight space, by the same
replacement argument as for $D$. Indeed, replacing $P_{il}$ in
$R_i g_i$ must leave a polynomial divisible by $R_i$. Since $g_i$
is mixed and irreducible, the replacement is divisible by $P_{il}$.

Specialize $W=\bigoplus_l W_l$ with $\dim W_l=b_l$. For general
blocks, $F(X_i,W_l)\doteq P_{il}$ if $l\ne c$. Cancelling gives
\begin{equation}\label{eq:separate-monodromy}
   g_i(X_i,\textstyle\bigoplus_l W_l)
         \doteq F(X_i,W_c)/P_{ic}(X_i).
\end{equation}
The quotient on the right is polynomial for every $W_c$, by
divisibility for general $W_c$. Comparing weights in the claim
gives $b_c=n_i y+z$, extending $y$ by zero off $S$. Here $z|_S$
corresponds to the weight of $P_{ic}$, so $z\ge0$ and $x_i\perp z$.
Now specialize $W_c=\bigoplus_{s=1}^{n_i}Y_s\oplus Z$ with
$\dim Z=z$. Since $F(X_i,Z)\doteq P_{ic}$ for general $Z$, the
right side becomes the product in the claim with distinct
irreducible factors. Its covering over the $W_c$ space is
transitive. Indeed, move the general $Y_s$ to a permuted tuple
through the open set of such products, then close the path by a
change of bases permuting the summands. This realizes the chosen
permutation on the components.

For $i,j$ of different colors the right sides
of~\eqref{eq:separate-monodromy} use independent blocks. Their
product covering is therefore transitive and remains so over the
open set of general blocks where both identities hold. This is
a restriction of the original covering, proving the lemma.
\end{proof}

\subsection{The directed graph}

Fix general $W$. For each $i$ choose a component at $W$ and a
general $X_i$ on it. At this simple zero choose generators $f_i$
and $\psi_i$ of the kernel and dual cokernel of $d(X_i,W)$.
We will need the following description of the subrepresentations
they determine.

\begin{lemma}[Two subrepresentations]\label{lem:dual-kernel}
Both $\operatorname{im} f_i$ and $K_i$ given by
\begin{equation}\label{eq:joint-kernel}
       (K_i)_v=\bigcap_{p:u\to v}\ker(\psi_i)_p
\end{equation}
are general points of components of their respective quiver
Grassmannians in $W$.
\end{lemma}

\begin{proof}
Write $X,f,\psi,K$ for the chosen data. The equations for $\psi$ are
\[
       \sum_{p:u\to v} X_p\psi_p=\psi_q W_q
\]
where $q$ is the unique outgoing arrow at $v$, with right side zero
at the center. Thus $K$ is a subrepresentation.

For either construction, fix the dimensions of the resulting
subrepresentation and first vary $W$ as well. Over the incidence
of $(W,I)$ with $I\subset W$, the choices giving $I=\operatorname{im}f$
are vertex surjections $X_v\to I_v$, followed by free choices of
the kernel and extension blocks of $X$. For $I=K$ choose instead
injections
\[
       W_v/I_v\longrightarrow\bigoplus_{p:u\to v} X_u
\]
whose components are the $\psi_p$. The displayed equations prescribe
the joint map $\bigoplus_{p:u\to v}X_u\to X_v$ on their image and
leave its values on a complement free. This works because $I$ is
a subrepresentation.

Both constructions are smooth with irreducible fibers over the
subrepresentation incidence, so their total spaces are irreducible.
The open set of corank one avoiding all other factors is nonempty
for the generic dimensions in question. There each marking is a
nonzero vector on a line over the mixed divisor. In particular the
marked general points are general in these incidences, since both
the rank of $f$ and the dimensions in~\eqref{eq:joint-kernel}
are constant on a dense open set of the divisor. For general $W$
this open set is dense in every component of the fiber, by the
fiber dimension theorem. Since each component projects dominantly
to a Grassmannian component by the descriptions above, the result
follows.
\end{proof}

An off-diagonal arrow block from $X_j$ to $X_i$ induces a map
$L_{ji}$ from the domain of $d(X_i,W)$ to the target of $d(X_j,W)$
by composition, with the sign of~\eqref{eq:diff}. Explicitly, if
the blocks are $B_p:(X_j)_x\to(X_i)_y$ for $p:x\to y$, then
$L_{ji}f_i=(-(f_i)_y B_p)_p$. Use the same notation for $P$.

\begin{proposition}[A directed cut]\label{prop:directed-cut}
If $h\ge2$, the indices of Lemma~\ref{lem:allocation} admit a
partition into nonempty sets $A_1,A_2$ such that for $i\in A_2$,
$j\in A_1$,
\begin{equation}\label{eq:cut-vanish}
  \psi_j L_{ji}f_i=0,\qquad
  \psi_j L_{jP}d(P,W)^{-1}L_{Pi} f_i=0.
\end{equation}
This holds for every choice of components, general points on them,
all arrow blocks and every $P$ with $d(P,W)$ invertible.
Omit the second expression if $p=0$.
\end{proposition}

\begin{proof}
First fix the chosen components. Draw $i\to j$ for $i\ne j$ when
either expression can be nonzero. All these nonvanishings can be
realized simultaneously by general choices, since the parameter
spaces are irreducible.

Perturb the direct sum by $t$ times general blocks to and from $P$,
and $t^2$ times general blocks between distinct $X_i$. Perturb each
$X_i$ by $t^2z_i$ times a direction pairing to one with $f_i,\psi_i$,
possible since the zero is simple. Taking the Schur complement of
$d(P,W)$ leaves the diagonal blocks $d(X_i,W)$ plus terms in $t^2$.
Eliminating invertible minors of these corank-one blocks gives
the leading term
\[
    C t^{2m}\det(\operatorname{diag}(z_i)+M),\qquad C\ne0.
\]
For $i\ne j$ the entry $M_{ji}$ is the first expression
in~\eqref{eq:cut-vanish} minus the second. The direct blocks are
independent of those involving $P$, so the nonzero entries give
exactly our arrows.

If $m_l$ indices have color $l$, the coefficient of $t^{2m_l}$
in $H_l$ contains a nonzero multiple of $\prod_{l(i)=l}z_i$ from
the diagonal variations alone. Each $z_i$ already contributes two
powers of $t$, so no off-diagonal term can affect this coefficient.
The factors $D$ and $E$ are nonzero at our general choices by the
direct sum factorization. Since $\sum_l m_l=m$, comparison
of orders in~\eqref{eq:globalfactors} shows that each $H_l$ has
order exactly $2m_l$. Thus the displayed determinant factors by
colors, since each variable has degree one and already occurs
in the factor of its color. Comparing coefficients of
$\prod_{i\notin S}z_i$ shows that every principal minor on $S$
equals the product of its principal minors on the color classes.

A shortest directed cycle using several colors contradicts this
identity on its vertex set. Indeed every chord must go backwards
within a run of one color, since the chord and the return path
would otherwise give a shorter multicolored cycle. A cycle crossing colors must therefore enter each run at its
first vertex and follow the original cycle to the end of that run.
Thus the original cycle is the only one on this set using several colors.
Its nonzero term is exactly the difference in the minor identity,
up to sign.

Finally keep an arrow if it occurs for \emph{some} choice of the
two components. This condition is algebraic in the components,
hence invariant under monodromy over a sufficiently small open set.
Across different colors it holds for every choice if it holds for
one, by Lemma~\ref{lem:monodromy}. Within a color, transitivity on
the tail ensures a compatible head for every choice at the tail.
Thus a simple multicolored cycle could be realized with one choice
per vertex. Start just after a color change, choose successive
components around the cycle, and use the unrestricted final arrow.
This contradicts the preceding paragraph. Every strongly connected
component therefore has one color. Take $A_2$ to be a sink component
and $A_1$ its nonempty complement.
\end{proof}

\subsection{From the cut to a subrepresentation}

We finish the proof of Theorem~\ref{thm:mixed}. The idea is to
construct a nonzero proper subrepresentation $L\subset W$ such that,
as the extension of $W/L$ by $L$ varies, all the moving factors
of the determinant remain fixed up to scalar. We will see that the
scalars must be constant, contradicting stability.

\begin{proof}[Proof of Theorem~\ref{thm:mixed}]
Suppose $h\ge2$ and take the partition $A_1,A_2$ in
Proposition~\ref{prop:directed-cut}.
The irreducible factors of $D(W)$
in~\eqref{eq:globalfactors} are precisely the equations of the
divisorial components of the unstable locus in $\operatorname{Rep}(Q,b)$.
Indeed, each such divisor is contained in the zero set of every
section. Conversely, a component depending on $W$ alone cannot meet
the semistable locus by Lemma~\ref{lem:mixed-ranks}. Thus the
argument in Proposition~\ref{prop:recover} gives exceptional
representations $D_1,\ldots,D_s$ with $D_i\perp D_j$ for $i<j$
and $D_i\perp W$ for general $W$. If their equations occur with
multiplicities $m_j$ then $p=\sum_j m_j\dim D_j$, by comparing
weights. This includes the case $p=0$.

Fix a general $W$. For $i\in A_2$ let $I=\operatorname{im} f_i$.
For $j\in A_1$ let $K$ be the joint kernel of the reverse maps
$(\psi_j)_a$ and put $J=W/K$. Make these choices independently on
each component at $W$. The first vanishing in~\eqref{eq:cut-vanish},
applied one arrow at a time, gives $I\subset K$. By the second,
for every $P$ of dimension $p$ with $d(P,W)$ invertible the solution
$u$ of
\begin{equation}\label{eq:bridge-closure}
 d(P,W)u=\bigl((f_i)_y A_a\bigr)_{a:x\to y},
 \qquad A_a:P_x\longrightarrow (X_i)_y
\end{equation}
also takes values in $K$. Indeed, the remaining arrow blocks
are arbitrary, so each reverse map kills the corresponding image
of $u$. By Lemma~\ref{lem:dual-kernel}, $I$ and $K$ vary over
dense subsets of components of their quiver Grassmannians in $W$.

\smallskip
\noindent\emph{Enlarging $I$.}
Fix one such general $I$ and write $f=f_i$.
Starting with $I_0=I$, define $I_j$ by taking $I_j/I_{j-1}$ to be
the sum of the images of all maps
\[
               D_j\longrightarrow W/I_{j-1}.
\]
We first show that each $I_j$ lies in every general $K$ above.
A lift on vertex spaces $u:D_j\to W$ of a map to $W/I_{j-1}$ is characterized
by the condition that all entries of $d(D_j,W)u$ have images in
$I_{j-1}$. Since $d(D_j,W)$ is invertible, these lifts are spanned
by successive solutions of the equations
\[
 \begin{split}
  d(D_{i_1},W)u_1&=(f_y A_a)_a,\\
  d(D_{i_l},W)u_l&=((u_{l-1})_y B_{l,a})_a
                     \qquad(2\le l\le r),
 \end{split}
 \qquad i_1<\cdots<i_r=j,
\]
where $B_{l,a}:(D_{i_l})_x\to(D_{i_{l-1}})_y$ for $a:x\to y$.
Indeed, at each vertex a map into the sum of the previous images
can be written as a sum of maps factoring through those images.
This proves the spanning assertion by induction and linearity.
Each such chain is obtained from \eqref{eq:bridge-closure}.
Take $P$ block upper triangular with the $m_i$ copies of the
$D_i$ on the diagonal, so $d(P,W)$ is invertible. Place the $B_{l,a}$ in the indicated off-diagonal blocks of $P$,
set the other off-diagonal blocks to zero, and support $A$
on $D_{i_1}$. The indices strictly increase, so one copy of each
$D_i$ suffices. Thus all these lifts take values in $K$, as claimed.

We claim that $W/I_j$ is general in its dimension and that
$D_i\perp W/I_j$ for $i\le j$. For $j=0$ the generality follows
from the incidence of $I\subset W$, where the quotient is a free
diagonal block. At step $j$ put $B=W/I_{j-1}$ and $T=I_j/I_{j-1}$.
Since $T$ is a quotient of a sum of copies of $D_j$, we have
$\operatorname{Ext}^1(D_i,T)=0$ for $i\le j$ by heredity.
Thus every map $D_i\to B/T$ lifts to $B$ and so vanishes, by
induction for $i<j$ and by construction for $i=j$.
The Ext groups with $B/T$ vanish since it is a quotient of $W$.
Also $\operatorname{Hom}(T,B/T)=0$, so $T$ is an isolated point
of its quiver Grassmannian in the general representation $B$.
Hence $B/T$ is general, again by the free diagonal block in the
incidence. This proves the claim. In particular $D_i\perp I_s$
by the exact sequence for $I_s\subset W$.

\smallskip
\noindent\emph{One subrepresentation for the whole cut.}
Put $R=I_s$. We have $\operatorname{Hom}(R,J)=0$ for general
$K$ in each of the indicated components. Indeed $W/R$ is general,
so $\operatorname{Ext}^1(K/R,J)=0$. Thus restriction gives a
surjection
\[
          \operatorname{Hom}(K,J)\longrightarrow
          \operatorname{Hom}(R,J).
\]
But the source is the tangent space to the smooth quiver
Grassmannian at $K$, and the restriction is zero because every
nearby $K$ contains $R$. Here we use that $R$ was constructed
independently of $K$ and that containment is closed.

Now take the largest subrepresentation $L\subset W$ satisfying
\[
 D_i\perp L\ \text{ for all }i,\qquad
 \operatorname{Hom}(L,W/K)=0\ \text{ for general }K
 \text{ in each indicated component}.
\] Such an $L$ exists because these properties are preserved
by sums. For the first property use that $L_1+L_2$ is the image
of $L_1\oplus L_2\to W$ in the perpendicular category. By construction
\[
        \operatorname{im}f_i\subset L\subset K
        \qquad (i\in A_2,\ K\text{ from }A_1)
\]
for general choices on every component. Thus $0\ne L\ne W$.
Moreover $L$ is isolated in its quiver Grassmannian. Indeed, the
defining vanishings persist for nearby subrepresentations of
the same dimension, by semicontinuity, testing one general $K$
from each component. All these subrepresentations must lie in $L$.
Consequently $L\perp W/L$, and the two diagonal blocks $L,W/L$
are independently general.

\smallskip
\noindent\emph{Varying the extension.}
Write $\ell=\dim L$. In bases adapted to $L$ fix both diagonal
blocks and vary all extension entries $z$, obtaining $W_z$.
For every $i$ we have
\[
          F(X_i,W_z)=s_i(z)F(X_i,W)
\]
as polynomials in $X_i$. Indeed, at a general point of any
component of $g_i(-,W)=0$, if $i\in A_2$ then $f_i$ maps into
$L$ and remains a morphism into $W_z$. If $i\in A_1$ the reverse
maps kill $L$, so $\psi_i$ still annihilates the image of
$d(X_i,W_z)$. Thus all the distinct factors of $g_i(-,W)$ divide
the left hand side. The fixed factor $R_i$ also divides it and
is relatively prime to them. Equality of degrees proves the
assertion, and comparison of one coefficient gives a polynomial
$s_i$ nonzero at the original extension.

The locus of $W'$ where $F(-,W')$ in dimension $x_i$ is identically
zero has codimension at least two, since there is no factor in
$W'$ alone. The same holds in the space of extension entries.
Indeed, the incidence recording a subrepresentation of dimension
$\ell$ projects smoothly to the ambient representation space at
every extension of our two blocks, since
$\operatorname{Ext}^1(L,W/L)=0$. On this smooth open set the
inverse image still has codimension at least two. In adapted
bases the two diagonal blocks and the extension entries are
independent parameters, so the bound persists for general
diagonal blocks by the fiber dimension theorem. Hence $s_i$ is constant, since a nonconstant
polynomial would vanish on a hypersurface.

Scaling the $L$ block now gives
$s_i(cz)=c^{-\langle x_i,\ell\rangle}s_i(z)$, so
$\langle x_i,\ell\rangle=0$. Also $\langle p,\ell\rangle=0$
since $D_j\perp L$ for every $j$. Summing yields
$\langle a,\ell\rangle=0$, contrary to stability of $W$.
\end{proof}

\section{Bounding the anticanonical weight}\label{sec:canonical}

\subsection{An estimate on every facet}\label{sec:margin}
Write $\kappa_a(x)=\langle a,x\rangle-\langle x,a\rangle$.
The point of considering one facet at a time is that it presents a
general representation as an extension. On the space of extension
classes the two weights we wish to compare have simple meanings.
One measures the dimension of this space, the other the degree of
the determinant on it.

\begin{proposition}[The facet estimate]\label{prop:canonical-margin}
Let $a,b$ be sincere, $a\perp b$, and $k=a\circ b>1$.
Suppose $a,b$ are stable for $\sigma=-\langle-,b\rangle$ and
$\theta=\langle a,-\rangle$, respectively, and $\langle a,a\rangle<0$.
If $F$ has a unique mixed factor, then $4k\sigma-\kappa_a$ is
effective on $\operatorname{Rep}(Q,a)$.
\end{proposition}

\begin{proof}
By stability the effective cone spans $\{\xi:\xi(a)=0\}$.
By~\cite[Thm.~5.1 and Cor.~5.2]{DW11} its facet inequalities
are of the form $\xi(m\gamma)\le0$, where
\[
 a=m\gamma+n\delta,\qquad
 \gamma\circ\delta=1,\qquad l=-\langle\delta,\gamma\rangle\ge0 .
\]
Here $\gamma,\delta$ are Schur roots, $m,n\ge1$ and a root of
negative Euler square has multiplicity one. By the generalized
Fulton theorem~\cite[Thm.~2.22]{DW11}, $(m\gamma)\circ(n\delta)=1$. Thus a general $U$
has a unique subrepresentation $M$ of dimension $m\gamma$.
Write $N=U/M$. Then
\[
 e=-\sigma(M)=\sigma(N)>0,\qquad
 -\kappa_a(m\gamma)=lmn.
\]
We must prove $lmn\le4ke$. We may assume $l>0$.

\smallskip
\noindent\emph{Counting lines.}
Fix independently general $M,N$ and vary the class of the extension
$0\to M\to U\to N\to0$ in
\[
 L=\operatorname{Ext}^1(N,M),\qquad H=\operatorname{Aut}(M)\times
 \operatorname{Aut}(N).
\]
The incidence defining $M$ has free diagonal and extension blocks.
Thus any invariant dense open condition on $U$ holds for general
$M,N$ and a general class in $L$.
We have $\operatorname{Hom}(N,M)=0$, as a nonzero map would give
a nonscalar endomorphism of $U$. Thus $\dim L=lmn$. By uniqueness
of $M$, two general extensions have isomorphic middle terms exactly
when their classes belong to the same $H$-orbit.

The $k$ coordinates of $F(U,-)$ are forms on $L$ transforming by
a common character of $H$. Indeed choose linear representatives of
the extension classes. Changing representatives acts by block
unipotent matrices, and scaling $M$ by $z$ scales the extension
class by $z$ and the determinant by $z^e$. Thus the forms have
degree $e$, divisible by both $m$ and $n$.

By Lemma~\ref{lem:constant-lines}, every rational curve through
a general $v\in L$ on which these projective coordinates are
constant lies generically in $Hv$. We claim that for any such
system of forms,
\begin{equation}\label{eq:line-dimension}
             \dim L\le(k-1)e+\dim H .
\end{equation}
Choose coordinates so only the first is nonzero at $v$. Requiring
the other $k-1$ to vanish identically on $v+tw$ imposes at most
$(k-1)e$ homogeneous equations of positive degree on $w$. Their
common zero set lies in $T_v(Hv)$, proving the claim.

\smallskip
\noindent\emph{The change of bases at each end.}
If $\gamma$ is real then $M=V^{\oplus m}$ for the exceptional
representation $V$ of dimension $\gamma$, and its group is
$\operatorname{GL}_m$. Otherwise its group is a torus of dimension
$m$. To see the latter when $m>1$, the root must be isotropic.
Two independent general representations of dimension $\gamma$
have zero Hom. Indeed near a pair $(V,V)$ with $V$ Schur, every
nonzero map is invertible by properness of the projective space
of maps, and a general pair is nonisomorphic since the orbit has
codimension one. Thus Ext also vanishes, and the direct sum of
$m$ such representations is general by~\cite[Thm.~2.13]{DW11}.
The same description applies to $N$.

For real $\gamma$, $L$ consists of $m$ rows in
$Z=\operatorname{Ext}^1(N,V)$, where $\dim Z=ln$. The rows are
independent at a general point, since a dependence would split off
a copy of $V$. Similarly, for real $\delta$ we have $n$ independent
columns in a space of dimension $lm$. In fact
\[
        m<ln\quad(\gamma\text{ real}),\qquad
        n<lm\quad(\delta\text{ real}).
\]
To see this, fix a $\theta$-semistable representation $T$ of
weight zero. There is no nonzero map in either direction between
$T$ and a general $W$ of dimension $b$. Otherwise the stable $W$
would be one of the finitely many stable factors of $T$, whereas
$W$ has no open orbit since $k>1$.

If $\gamma$ is real and $m=ln$, the rows are a basis, so the connecting map
$\operatorname{Hom}(M,V)\to\operatorname{Ext}^1(N,V)$ is an
isomorphism. Hence $U\perp V$, and $V$ is $\theta$-semistable.
But $\langle\gamma,b\rangle=e/m>0$ gives a nonzero map $V\to W$.
Likewise if $\delta$ is real and $n=lm$, the columns give $V\perp U$ for $V$ exceptional
of dimension $\delta$, by applying $\operatorname{Hom}(V,-)$.
Since $U$ is sincere, $V$ has no projective summand. The
Auslander--Reiten translate $T=\tau V$ satisfies $U\perp T$
by~\cite[Thm.~2.26]{DW11}. But $\langle\delta,b\rangle=-e/n<0$,
so $\operatorname{Hom}(W,T)\simeq\operatorname{Ext}^1(V,W)^*$
is nonzero. Both equalities are impossible.

\smallskip
\noindent\emph{Reducing the size of the matrices.}
A general linear group can account for almost all of $\dim L$
in~\eqref{eq:line-dimension}. We therefore replace any set of
rows or columns spanning more than half the ambient space by
a basis of its annihilator.

For instance, for real $\gamma$ let $m'=ln-m$ and $d=e/m$.
A change of row basis $g$ multiplies the forms by $(\det g)^d$,
so they give sections of $\mathcal O(d)$ on $\operatorname{Gr}(m,Z)$.
Taking annihilators identifies this polarized Grassmannian with
$\operatorname{Gr}(m',Z^*)$. On frames the resulting sections give
forms of degree $e'=m'd$, since the rank-deficient locus has
codimension $ln-m'+1\ge2$ and hence the forms extend. In particular
\[
      e'=lnd-e,\qquad \frac{e'}{m'n}=\frac e{mn}.
\]
Thus divisibility by both new sizes and the ratio we wish to
bound are preserved. The other group acts on the dual space by
the contragredient action, changing the common character at most
by a determinant twist. The rational curve property is preserved
as well. A curve of new frames gives a curve of original subspaces,
which lifts rationally to original frames by choosing a nonzero
minor. These lie generically in one orbit, and hence so do the
new frames. The column operation is identical.

If only one root is real, at most one replacement is needed.
If both are real we have $l$ matrices of size $m$ by $n$, a
description preserved by either operation up to duals. Moreover
\[
        m^2+n^2-lmn=\langle a,a\rangle<0
\]
is unchanged by either replacement. Hence $l\ge3$ and the new
sizes stay positive. Each operation decreases $m+n$, so we may
use $m,n,e$ for the final sizes and degree.

A torus contributes at most $e$ to $\dim H$ by divisibility.
A single general linear group contributes at most $lmn/2$ by
the reduction. For two such groups, label the sizes so $m\ge n$.
Since $1\le m/n\le l/2$,
\[
       \frac{m^2+n^2}{lmn}
          \le\frac12+\frac{2}{l^2}<\frac34 .
\]
Accordingly~\eqref{eq:line-dimension} gives $lmn\le(k+1)e$,
$2ke$ or $4(k-1)e$ according as there are zero, one or two
real roots. In all cases $lmn\le4ke$, and invariance of $e/(mn)$
gives the desired inequality on the original facet.
\end{proof}

\subsection{The anticanonical weight for flags}

\begin{corollary}[The anticanonical estimate]\label{cor:flag-margin}
In the stable case of Lemma~\ref{lem:strict-stable}, let $c$ have
value $r-p-2(u-1)$ on a block of $p$ equal parts starting at
position $u$, in each of the three partitions. Then $4k\lambda-c$
is dominant and effective on the product of the three partial flag
varieties, with the central determinant twist understood.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:mixed} to $(\beta,\alpha)$ from
\eqref{eq:two-weights}. We need the estimate for $\alpha$, so
dualize both representations. This reverses the arrows, exchanges
the arguments and negates the weights. It preserves stability
by exchanging subobjects and quotients, and preserves the determinant
up to sign. Thus Proposition~\ref{prop:canonical-margin} applies
to $(\alpha,\beta)$ on the opposite quiver. Reversing back gives
the effective weight $4k\theta-\kappa_\alpha$, since $\kappa_\alpha$
also changes sign.

With $\alpha_{i,0}=0$ and $\alpha_{i,l_i}=r$, the arm coordinates of
$\kappa_\alpha$ are
\[
     \alpha_{i,j+1}-\alpha_{i,j-1}=m_{i,j}+m_{i,j+1},
\]
exactly the consecutive gaps of $c$. The entries of $c$ average $r+1-2j$ on
each block, so each diagram has sum zero. This determines the
central twist. Since the simple at every arm vertex is a quotient,
effective weights have nonnegative arm coordinates. Thus
$4k\lambda-c$ is dominant, and the flag description
in~\eqref{eq:two-weights} gives the section after normalization.
\end{proof}

\section{A bound on the rank from Schubert curves}
\label{sec:curve-rank}

\begin{proposition}[Bounded rank]\label{prop:curve-rank}
In the stable case of Lemma~\ref{lem:strict-stable}, the rank
of a factor $\lambda$ from Lemma~\ref{lem:two-strict} is bounded
in terms of $k=c(\lambda)$.
\end{proposition}

Set $A=4k$. Corollary~\ref{cor:flag-margin} gives
\begin{equation}\label{eq:curve-input}
            A\lambda-c\quad\text{dominant and effective}.
\end{equation}
The weight $c$ is anticanonical since the tangent space of a flag
has graded pieces $\operatorname{Hom}(B_i,B_j)$ for $i<j$, with
$B_i$ the successive quotients. By Lemma~\ref{lem:iterating},
\eqref{eq:curve-input} holds in all four orientations.
Indeed, complementing reverses and negates $c$, so duality and
determinant twists transfer the estimate back from a complement.
We will add the degree inequalities for $\lambda$ and
$\lambda^{\mathsf T}$ on a single curve.

\subsection{Removing a box}

Regard $k$ as a top intersection number on $\operatorname{Gr}(r,E)$,
where $\dim E=r+t$. Delete a removable box $z$ from one of the
three diagrams of $\lambda$ to get a triple $\omega$ of total size
$rt-1$. For three general complete flags $F^\alpha_\bullet$ of $E$,
the conditions
\[
    \dim(W\cap F^\alpha_{a_i^\alpha})\ge i,\qquad
    a_i^\alpha=t+i-\omega_i^\alpha
\]
cut out a smooth projective curve, possibly disconnected.
Indeed, Kleiman transversality~\cite{Kle74} excludes positions
requiring two or more extra boxes. In particular all displayed
dimensions equal $i$, since a jump would require at least two
extra boxes. At these exact ranks each Schubert variety is smooth,
as its resolution recording the nested intersections is an
isomorphism there.

Fix one component $C$ with tautological sequence
$0\to S\to E\otimes\mathcal O_C\to Q\to0$ and Pl\"ucker degree
$D=-\deg S=\deg Q$. Omitting the flag index, put
\[
 S_i=S\cap(F_{a_i}\otimes\mathcal O_C),\qquad
 T_i=(F_{a_i}\otimes\mathcal O_C)/S_i\subset Q,\qquad
 d_i=-\deg(S_i/S_{i-1}),\qquad S_0=0 .
\]
These are subbundles by the exact ranks. The map
$S_i/S_{i-1}\to(F_{a_i}/F_{a_i-1})\otimes\mathcal O_C$
vanishes precisely when one can impose the extra box
$b=(i,\omega_i+1)$ in this flag. The vanishing is simple.
Indeed, the coefficient of the basis vector at $a_i$ in a pivot
vector at $a_i-1$ is a local equation for this extra condition,
and the other two Schubert varieties meet it transversely.
Thus $d_i$ counts these points and vanishes if $b$ is not
addable. Write $d_b=d_i$ for each addable box, including the flag
index in $b$. The $d_b$ in each flag sum to $D$.

\begin{lemma}[A branched pencil]\label{lem:branch-box}
We can choose $z$ and $C$ so that $m=d_z$ satisfies $2\le m\le k$.
Moreover, $C$ admits a map to $\mathbb P^1$ of degree $m$.
\end{lemma}
\begin{proof}
Over the product $Y$ of three complete flag varieties consider
the incidence of the flags with a solution of the original problem
$\lambda$. It is irreducible. Over a fixed $W$ the exact
Schubert positions form a product of orbits of its connected
stabilizer, dense in the fiber. Translating this irreducible fiber
by $\operatorname{GL}(E)$ gives the incidence. The projection to $Y$ has degree $k$.
It is finite outside a subset of codimension at least two. Indeed,
the inverse image of any divisor is a proper closed subset, so
its general fiber is finite, and the projection is proper.

This cover must branch along a divisor. Otherwise it would be
a connected \'etale cover of degree $k>1$ over a simply connected
open set. Here $Y$ is simply connected by its Schubert cells,
and deleting a complex subset of codimension at least two
preserves simple connectivity by general position.

A general line varying a single $F_a$ between $F_{a-1}$ and
$F_{a+1}$ meets a branch divisor for some flag and some $a$.
Indeed, the dual determinants of the tautological subbundles
form a Picard basis by the projective bundle formula, and their
degrees on these lines form the identity matrix. A nonzero effective
divisor cannot have trivial class. By transversality, the line
avoids the exceptional sets of codimension at least two and crosses
a general branch point transversely. At a general ramification
point the finite map has local form
$(u_1,\ldots,u_n)\mapsto(u_1^e,u_2,\ldots,u_n)$ with $e>1$.
The cover restricted to the line thus has nontrivial local
monodromy. Here the incidence is smooth at general points above a divisor.
Indeed, the positions with two extra boxes have codimension at
least two, and at the remaining positions the exact-rank
description above applies with the flags varying.

The step being varied must be $a=t+h-\lambda_h$ for some
removable box $z=(h,\lambda_h)$, since all other conditions are
redundant. Delete this box, so $a_h=a+1$. The new problem is
independent of $F_a$. On its curve the map
\[
 W\longmapsto ((W\cap F_{a+1})+F_{a-1})/F_{a-1}
              \ \in\ \mathbb P(F_{a+1}/F_{a-1})
\]
records the unique intermediate step solving the original problem.
Indeed, $\dim(W\cap F_{a-1})=h-1$ by the preceding condition
and the exclusion of two extra boxes. Its general fibers have
$k$ points in total, and the degree on each nonconstant component
is $d_z$. If all such degrees were one, the monodromy would be
trivial.
\end{proof}

\subsection{Three flags from a curve}

\begin{lemma}[The sum of squared degrees]\label{lem:curve-flags}
On each component $C$ we have $\sum_b d_b^2\le D^2+2$.
\end{lemma}
\begin{proof}
We construct three flags with increments $d_i^\alpha$ whose only
common endomorphisms are scalars. Let $g$ be the genus of $C$
and choose a line bundle $L$ of degree $g-1$ with
$H^0(L)=H^1(L)=0$. Indeed, for $g\ge1$ the effective locus in
$\operatorname{Pic}^{g-1}(C)$ has dimension at most $g-1$,
and for $g=0$ take $\mathcal O(-1)$. Set
\[
 U=H^0(Q\otimes L),\qquad U_i^\alpha=H^0(T_i^\alpha\otimes L)
 \subset U .
\]
Since $Q$ and $T_i^\alpha$ are quotients of trivial bundles,
their twists by $L$ have vanishing $H^1$. Riemann--Roch gives
$\dim U=D$ and $\dim U_i^\alpha=\deg T_i^\alpha
=\sum_{j\le i}d_j^\alpha$.

Fix $x\in C$. We claim that the space of maps
\[
 f:S_x\to U,\qquad f(S_{i,x}^\alpha)\subset U_i^\alpha
                 \quad\text{for all }\alpha,i
 \tag{*}
\]
has dimension one. Consider the sheaf $\mathcal H_x$ of maps
$S_x\otimes\mathcal O_C\to Q$ taking $S_{i,x}^\alpha$ into
$T_i^\alpha$. The indicated linear conditions at $x$ cut out
$T_xC$, since a tangent vector $S_x\to E/S_x$ preserves a rank
condition precisely when it maps $S_{i,x}^\alpha$ into
$(F^\alpha_{a_i^\alpha}+S_x)/S_x$. Thus the generic kernel has
dimension at most one. The natural projection $S_x\to Q_y$
satisfies all these conditions for every $y$ and is nonzero
for $y\ne x$. Hence $\mathcal H_x$ is a line subbundle, since
its quotient in $\operatorname{Hom}(S_x,Q)$ is torsion-free.
The projection vanishes simply at $x$, its derivative being up
to sign the differential of $C\hookrightarrow\operatorname{Gr}(r,E)$.
Thus $\mathcal H_x\simeq\mathcal O_C(x)$. The space in $(*)$ is
$H^0(\mathcal H_x\otimes L)=H^0(L(x))$, of dimension one.

To see how the maps in $(*)$ vary, put $M=K_C\otimes L^{-1}$.
The boundary isomorphisms and Serre duality give
\[
 U^*=H^1(S\otimes L)^*=H^0(S^*\otimes M),\qquad
 (U_i^\alpha)^*=H^0((S_i^\alpha)^*\otimes M).
\]
The maps $U^*\to(U_i^\alpha)^*$ are restriction by functoriality.
Thus the transpose $f_x$ of evaluation at $x$, after trivializing
$M_x$, satisfies $(*)$. The images of the $f_x$ span $U$ even
when $x$ ranges over a nonempty open set, since a section vanishing
there is zero.

If $B\in\operatorname{End}(U)$ preserves the three flags, then
$B f_x=c_x f_x$ for general $x$ by $(*)$. Each $c_x$ is an eigenvalue
of $B$, and for any fixed $c$ the condition $B f_x=c f_x$ is closed
by the evaluation description. Irreducibility gives one $c$ on a
dense open set, whence $B=c$ by spanning.
Preserving one flag imposes $\tfrac12(D^2-\sum_i(d_i^\alpha)^2)$
linear conditions. Together these have rank $D^2-1$, so
\[
 D^2-1\le\tfrac12\bigl(3D^2-\sum_b d_b^2\bigr).
 \qedhere
\]
\end{proof}

\subsection{An example in the six-dimensional ambient space}
To illustrate the two curve lemmas, take $r=t=3$ and $\lambda^{(1)}=\lambda^{(2)}=\lambda^{(3)}=(2,1,0)$.
The top intersection number is two. By permuting the flags and
transposing, we may take the box of Lemma~\ref{lem:branch-box}
to be $z=(1,2)$ in the first diagram. Thus the three shapes after
deletion are $(1,1,0),(2,1,0),(2,1,0)$.

The table counts the points obtained by adding a box in each row,
initially summed over all components. They follow from Pieri's rule
by multiplying $s_{(1,1)}s_{(2,1)}$, together with the original
coefficient at $z$.
\[
\begin{array}{c|ccc|c}
 \text{diagram}&\text{row }1&\text{row }2&\text{row }3&\text{sum}\\ \hline
 1&\textcolor{darkblue}{2}&0&1&3\\
 2&1&1&1&3\\
 3&1&1&1&3
\end{array}
\]
For instance, adding the bottom box to the first diagram gives a
determinant twist and leaves two complementary diagrams, hence one
point. The component of Lemma~\ref{lem:branch-box} has $m=2$ and
$D\le3$. If $D=2$, the first row of the table contributes at least
four to the sum of squares on this component, and each of the other
two contributes at least two. This contradicts $D^2+2=6$. Thus
$D=3$ and there are no other components. In this case
\[
             \sum_b d_b^2=5+3+3=11=D^2+2.
\]
Removing the marked entry leaves a sum of squares of just seven.
This is the gain used below.

\subsection{Adding the row and column estimates}

Choose $z$ and $C$ as in Lemma~\ref{lem:branch-box}. Write $g$
for the genus of $C$. Passing to annihilators in $E^*$ transposes
the diagrams and replaces $S$ by $Q^*$. Both $D$ and the degrees
$d_b$ are unchanged, since a box and its transpose impose the same
extra condition. All sums over boxes include the three diagrams.

\begin{lemma}[Adjunction and the pencil]\label{lem:curve-degrees}
With $b=(i,j)$ we have
\[
 \sum_b(i+j-2)d_b=(r+t)D+2g-2,\qquad
 g\le(m-1)(D-1).
\]
\end{lemma}
\begin{proof}
A tangent vector $f:S\to Q$ satisfies one Schubert condition
when $f(S_i)\subseteq T_i$ for all $i$. Imposing these conditions
in order gives the normal bundle graded pieces
$\operatorname{Hom}(S_i/S_{i-1},Q/T_i)$, since each new
obstruction is an arbitrary map on the next quotient. Their degrees
are $\omega_i d_i+\sum_{h>i}d_h$, as $Q/T_i$ has rank $\omega_i$
and $\deg T_i=\sum_{h\le i}d_h$. Summing and using $j-1=\omega_i$
gives the left side. By transversality this is the degree of the
normal bundle of $C$, namely $\deg(S^*\otimes Q)-\deg T_C$.

Pair the map of degree $m$ with a general pencil of Pl\"ucker
hyperplanes. Such a pencil has no base points on $C$ and separates
the points of a general fiber, since we may require it to separate
one reduced fiber. The resulting map to
$\mathbb P^1\times\mathbb P^1$ is birational onto a curve of bidegree
$(D,m)$, whose arithmetic genus is $(D-1)(m-1)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:curve-rank}]
For each flag, write $x_1>\cdots>x_l=0$ for the distinct parts
of its original partition, and $p_i$ for their multiplicities.
Number the column blocks in reverse order, with sizes
\[
 q_1=t-x_1,\qquad q_i=x_{i-1}-x_i \quad(2\le i\le l).
\]
Strictness gives $q_1>0$. The first row of block $i$ meets the first
column of the corresponding block at an addable box of $\lambda$.
Every addable box of $\omega$ except $z$ is such a box. Write
$p_b,q_b$ for the original row and column block sizes at $b$,
including $b=z$, which ends both its blocks. In particular, if
$z$ ends row block $h$, then $p_z=p_h$ and $q_z=q_{h+1}$.

Form the arrays $P=(p_i/r)$ and $R=(q_i/t)$ over the three flags.
In the same indexing let $v_b=d_b/D$ for $b\ne z$, putting zero
at any original addable box lost on deleting $z$. Then
\[
 \|P\|^2,\ \|R\|^2<1,\qquad
 \|v\|^2\le (D^2+2-m^2)/D^2\le1
\]
by Lemmas~\ref{lem:iterating} and~\ref{lem:curve-flags}.
We claim that
\begin{equation}\label{eq:combined-block}
 r(1-\langle P,v\rangle)+t(1-\langle R,v\rangle)
          \le 2(A+2)(m-1).
\end{equation}

For a weight $w$ of total size $ru$ on the flags of $S$, write
\[
 \Theta_w(S)=(\det S)^u\otimes
    \bigotimes_{\alpha,i}
         \bigl((S_i^\alpha/S_{i-1}^\alpha)^*\bigr)^{w_i^\alpha}.
\]
For $Q^*$ use $t$ in place of $r$. The degree of the determinant twist is $-uD$. At each
addable $b=(i,j)$ we have $\omega_i=j-1$. Restoring $z$ increases
the corresponding weight by one and adds $d_z=m$ to the degree.
Thus
\begin{align}
 \deg\Theta_\lambda(S)&=\sum_b(j-1)d_b-tD+m,\label{eq:theta1}\\
 \deg\Theta_{\lambda^{\mathsf T}}(Q^*)&=\sum_b(i-1)d_b-rD+m.
 \label{eq:theta2}
\end{align}
The sum is $2g-2+2m$ by Lemma~\ref{lem:curve-degrees}.

The invariant section in~\eqref{eq:curve-input} does not vanish
identically on $C$. Indeed, in the original incidence problem the
three flags induced on a fixed solution $W$ can be chosen arbitrarily.
Irreducibility and generic finiteness therefore give nonvanishing at
every solution for general ambient flags. On a general fiber of the
pencil the induced flags agree with those on $C$, since
$W\cap F_a=W\cap F_{a+1}$ at the changed step. This also holds
for the transposed problem by the same argument.
Consequently
\[
 A\deg\Theta_\lambda(S)\ \ge\ \sum_{\alpha,i}c_i^\alpha d_i^\alpha
 =3rD-2\sum_b(i-1)d_b-\sum_{b\ne z}p_b d_b+(p_z-2)m.
\]
Indeed, for $b\ne z$ the block begins at $i$, while the block
of $z$ begins $p_z-1$ rows earlier. Add the transposed inequality, which interchanges
$r,t$, $i,j$ and $p,q$. Using adjunction once more gives
\begin{align*}
 (r+t)D-\sum_{b\ne z}(p_b+q_b)d_b
 &\le 2(A+2)(g-1+m)-(p_z+q_z)m\\
 &\le 2(A+2)(m-1)D.
\end{align*}
Dividing by $D$ proves~\eqref{eq:combined-block}.

\smallskip
\noindent\emph{Bounding the rank.}
Suppose $r\to\infty$ with $k$ fixed. Each partition has at least
two blocks, as a zero partition would give $k\le1$. By dominance
in~\eqref{eq:curve-input} we have $p_i+p_{i+1}\le A(x_i-x_{i+1})$.
Summing in one flag gives $r\le Ax_1\le At$, so $t\to\infty$,
and likewise $s\to\infty$ by complementing.

Both terms on the left of~\eqref{eq:combined-block} are nonnegative
by Cauchy--Schwarz, and $m\le k$. Since
$\|P-v\|^2\le2(1-\langle P,v\rangle)$ and similarly for $R$,
we have $\|P-R\|\to0$ and $\|P\|\to1$, the latter since
$\langle P,v\rangle\to1$ and $\|v\|\le1$. Apply this conclusion also to the
complementary triple, which reverses each sequence of row blocks.
Comparing the first entries in both orientations gives
\[
 \sum_\alpha P_1^\alpha=2-s/t+o(1),\qquad
 \sum_\alpha P_{l_\alpha}^\alpha=2-t/s+o(1).
\]
Indeed the three widths sum to $s+t$ in either orientation.
Both left sides are at most one by~\eqref{eq:end-blocks}, so
$s/t\to1$. Now each internal gap $q_{i+1}$ is paired with $p_{i+1}$
in the original diagram and with $p_i$ in its complement. Thus
\[
 P_{i+1}=q_{i+1}/t+o(1),\qquad P_i=q_{i+1}/s+o(1)
\]
uniformly in the flags and blocks. In particular the largest
difference $\delta$ between adjacent entries of $P$ in any flag
tends to zero.

Finally, in a flag of length $l$, average over $\min(l,L)$
consecutive entries containing the largest entry, for any fixed
positive integer $L$. Since the entries sum to one,
\[
 \sum_i P_i^2\le \max_i P_i\le \frac1l+\frac1L+L\delta .
\]
After passing to a subsequence the three lengths $l_\alpha$ are
each nondecreasing. By Cauchy--Schwarz,
$\sum_\alpha 1/l_\alpha\le\|P\|^2<1$, so the first reciprocal sum
is a common upper bound strictly below one. Taking $L$ large
and then $\delta$ small contradicts $\|P\|^2\to1$.
\end{proof}

\subsection{Finiteness in bounded rank}
\label{sec:bounded-rank}
We recall the geometric lemma of Garber, Pak and Slonim
\cite[Lemma~1.4]{GPS26} in the form needed here.

\begin{lemma}[Finiteness in fixed rank]\label{lem:bounded-rank}
For fixed $r$ and $k>0$, only finitely many stretching polynomials
occur for triples in $r$ rows with coefficient $k$.
\end{lemma}
\begin{proof}
The hive polytopes in~\eqref{eq:hive-intro} have the form
$\{x:Mx\le b\}$, where $M$ depends only on $r$ and $b$ is integral.
Translating a lattice point to the origin makes $b\ge0$ without changing the
lattice counts in any integral dilation.

Given an infinite sequence, pass to a subsequence on which each
entry of $b$ is constant or tends to infinity. Retain only the
constant inequalities and call their intersection $P$. Every
lattice point of $P$ belongs to every sufficiently late polytope,
so $P$ has at most $k$ lattice points. Since $0\in P$, this rational
polyhedron must be bounded. Otherwise its recession cone would
contain a nonzero integral direction. Eventually all discarded
inequalities hold throughout $P$, so the polytopes stabilize.
This excludes a sequence of distinct stretching polynomials.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $k<0$ the set is empty. The cases $k=0,1$ follow from saturation and Fulton's theorem.
For $k>1$, Lemma~\ref{lem:two-strict} gives at most $\log_2 k$
nonconstant factors, since their values at one multiply to $k$.
In the binomial cases of Lemma~\ref{lem:strict-stable} there are
only finitely many possibilities, as $u+v\le\binom{u+v}{u}\le k$.
For each remaining factor, Proposition~\ref{prop:curve-rank} bounds
the rank in terms of its value at one, a divisor of $k$.
Lemma~\ref{lem:bounded-rank} gives finitely many choices for each
factor and hence for the product.
\end{proof}

\section{LR coefficients equal to three}\label{sec:three}

By Lemma~\ref{lem:two-strict} and Fulton's theorem we may discard
all factors of value one. Since three is prime, exactly one factor
remains. In the binomial cases of Lemma~\ref{lem:strict-stable},
$\binom{u+v}{u}=3$ forces $\{u,v\}=\{1,2\}$, giving the two
polynomials in Theorem~\ref{thm:three}. We will show that in the
stable case both orientations give $\binom{N+2}{2}$.

\subsection{The two maps to the plane}\label{sec:k3dimension}
Set $(a,b)=(\beta,\alpha)$ and use the notation of
Section~\ref{sec:sheaves}. In particular $A=\operatorname{Rep}(Q,a)$,
$B=\operatorname{Rep}(Q,b)$, $G=\operatorname{GL}(b)$ and
$X=B^{\rm ss}_\theta$, where $\theta=\langle a,-\rangle$.
Write $M_b=X/\!/G$ and let $L_b$ be the ample line bundle
descended from $\theta$~\cite[Prop.~3.1]{She17}. Thus
\[
 d_b=\dim M_b=1-\langle b,b\rangle\ge2,\qquad
 P_b(n)=h^0(M_b,L_b^n)=c_{1,n}(\lambda)\quad(n\ge1).
\]
We use the same notation on the $a$ side, with
$\sigma=-\langle-,b\rangle$ and $P_a(n)=c_{n,1}(\lambda)$.
Passing to the opposite quiver exchanges the two sides.
Both polynomials agree with the respective Euler characteristics
for all integers $n$, by agreement in large degree.

By reciprocity,
\[
       F(U,W)=f_0(U)g_0(W)+f_1(U)g_1(W)+f_2(U)g_2(W)
\]
for bases of the two spaces of sections. We will prove that
the differential of $U\mapsto[F(U,-)]$ has rank $d_a$ at a
general $U$. Since the target is a plane, this forces $d_a=2$.
First we need to know that a general $U$ gives a general section
up to scalar, so that we can apply Bertini's theorem.

\begin{lemma}[The base locus]\label{lem:three-base}
On each semistable locus the three sections have common zero set
of codimension at least three. Both maps to the plane are dominant.
\end{lemma}
\begin{proof}
We adapt Sherman's two-morphism argument~\cite[Sections~6--8]{She17}.
On $A^{\rm ss}_\sigma$ there is no divisorial base component by
Lemma~\ref{lem:mixed-ranks} on the opposite quiver.
If $Z$ were a base component of codimension two, then
$Z\times B^2$ would be an irreducible component of
\[
          F(U,W_1)=F(U,W_2)=0
           \quad\text{in } A^{\rm ss}_\sigma\times B^2.
\]
Indeed, off the base locus these are two nonzero equations in
separate sets of variables. Over the base locus the codimension
is already at least two.

At a general point of this component choose general morphisms
$\phi_j:U\to W_j$ and set $S_j=\ker\phi_j$, $T=S_1\cap S_2$.
Consider the full incidence with the dimensions of $S_1,S_2,T$
fixed. It is irreducible. Choose the two systems of vertex
subspaces with their specified intersection, the maps of $U$
preserving both systems, and injections of the vertex spaces
of $U/S_j$ into those of $W_j$. The remaining arrow blocks of
$W_j$ are free. The ranks in this construction are constant
in adapted bases. Thus on the semistable open set the closure
of the image of this incidence is exactly $Z\times B^2$, since
it contains that component and satisfies both equations.
Over a dense open of $Z\times B^2$ the two Hom spaces form vector
bundles. The chosen ranks of $\phi_1,\phi_2$ and $(\phi_1,\phi_2)$
are the generic ones, so our choices form a dense open set of
the incidence there.

At a general point of the incidence, $(S_1,T)$ is general among
representations with a marked subrepresentation of the indicated
dimensions, independently of $W_1$~\cite[Lemma~7.2]{She17}.
Indeed, a general $W_1$ admits a flag $I'\subset I$ of dimensions
$\dim(S_2/T),\dim(U/S_1)$, by taking images under $\phi_1$.
For any such $(S_1,T)$ take $U=S_1\oplus I$, $S_2=T\oplus I'$
and project onto $I$ for $\phi_1$. One can freely complete
$U/S_2$ to a representation $W_2$ of dimension $b$.
This proves dominance for the full incidence.

For fixed general $U$ in $Z$ the corank is constant as $W_1$
varies in a dense open set. The differential in $W_1$ therefore
vanishes from kernel to cokernel. Evaluating at $\phi_1$ gives
\[
 \operatorname{Ext}^1(U,W_1)\simeq\operatorname{Ext}^1(S_1,W_1)
\]
by the computation preceding Lemma~\ref{lem:mixed-ranks}.
But $\langle\dim R,b\rangle\ge0$ for every $R\subset S_1$ by
semistability of $U$. Hence Sherman's vanishing theorem for a
general marked subrepresentation~\cite[Prop.~8.1]{She17} gives
$\operatorname{Ext}^1(S_1,W_1)=0$, contradicting $F(U,W_1)=0$.

Finally, if the image of either map were not dense, two lines
meeting outside its closure would give sections vanishing
simultaneously only on the base locus. Their common zero set is
nonempty by ampleness and the dimension of the quotient. Upstairs
it has codimension at most two, a contradiction.
\end{proof}

\begin{lemma}[The locus of corank at least two]\label{lem:three-corank}
For general $U$, the locus in $X$ where $d(U,W)$ has corank at
least two has codimension at least four.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:three-base} and Bertini's theorem the divisor
$D_U=V(F(U,-))\cap X$ is smooth off the base locus. Corank at
least two implies singularity. Thus any counterexample would
contain a whole codimension-three component $Z$ of the base
locus. We can fix $Z$ independently of $U$, since there are
finitely many components and the condition on all of $Z$ is
closed in $U$.

At a general point of $A\times Z$, write $h$ for the corank
and mark a general $f:U\to W$ with cokernel $T$.
For fixed general $W\in Z$, varying $U$ preserves the corank
locally. As in the preceding lemma, this time differentiating in
$U$, we get $\dim\operatorname{Ext}^1(U,T)=h$.
Since the choice of $f$ contributes $h$ parameters,
\eqref{eq:rank-codim} gives $2h\le3$, impossible for $h\ge2$.
\end{proof}

\subsection{A vanishing on the quotient}
The section ring of $L_b$ is Cohen--Macaulay by
Hochster--Roberts~\cite{HR74}, since it is the invariant ring of
the polynomial ring on $B$ with one additional variable of the
appropriate character. Hence
\[
 H^j(M_b,L_b^n)=0\qquad(0<j<d_b,\ n\in\mathbb Z)
\]
by the identification with the degree $n$ part of local cohomology
in degree $j+1$ at the irrelevant ideal. We also need the following
vanishing when $M_b$ is a surface.

\begin{proposition}\label{prop:surface}
We have $H^2(M_b,L_b^{-1})=0$. In particular, if $d_b=2$
then $P_b(-1)=0$.
\end{proposition}
\begin{proof}
Only $d_b=2$ remains. In this case $\langle b,b\rangle=-1$, so
$b$ is indivisible. Perturb $\theta$ slightly in $b^\perp$ to a
rational weight $\zeta$ nonzero on every nonzero proper subdimension
of $b$, preserving all nonzero signs, and clear denominators.
This is possible since no such vector is proportional to $b$.
We have
\[
 B^{\rm st}_\theta\subset B^{\rm st}_\zeta
      = B^{\rm ss}_\zeta\subset B^{\rm ss}_\theta .
\]
The middle quotient $Y$ is a smooth projective surface~\cite[Remark~5.4]{King94}.
The inclusions induce a birational morphism $\pi:Y\to M_b$,
an isomorphism over the $\theta$-stable locus.

We claim $h^0(Y,-K_Y)\ge6$. We give the rigidity argument
of~\cite{BBFPR25,BP26} in this case. By the removal of unstable
divisors in Proposition~\ref{prop:recover}, we may present $Y$
as a stable quiver quotient with unstable locus of codimension
at least two. Indeed $\zeta$ is effective on the sincere vector
$b$, and its space of sections has dimension greater than one
by the generalized Fulton theorem since $Y$ is a surface.
The equivalence~\eqref{eq:perp-stack} preserves stabilizers
and closed orbits on the corresponding semistable loci.

In this presentation write $E_{ij}$ for the descent of
$P_i^*\otimes P_j$, on which the scalar stabilizers act trivially.
Differentiating the change-of-basis action gives the exact sequence
\[
 0\to\mathcal O_Y\to\bigoplus_i E_{ii}\to
     \bigoplus_{p:i\to j} E_{ij}\to T_Y\to0 .
\]
We have $H^1(Y,E_{ij})=0$ by~\eqref{eq:tautological} and
affineness of the quotient map. Also $H^2(Y,E_{ii})=0$.
Indeed by Serre duality and the trace pairing it suffices to rule
out sections of $E_{ii}\otimes K_Y$. Upstairs these extend to
polynomial matrices by the codimension assumption. Scaling a
source vertex with an outgoing arrow by $z$ multiplies the
outgoing arrow matrices by $z^{-1}$ and acts trivially on the
endomorphism fibers. By the displayed sequence it acts on the
canonical line by $z^e$, where $e>0$ is the total number of
entries of the outgoing matrices. No nonzero polynomial can
transform this way. The same argument gives $h^0(Y,2K_Y)=0$.

Thus $H^1(Y,T_Y)=0$ by the sequence and $\dim Y=2$.
Moreover $\chi(Y,\mathcal O_Y)=1$, since $\mathcal O_Y$
is a summand of $E_{ii}$ by trace. Riemann--Roch and Noether's
formula now give
\[
 0\le\chi(Y,T_Y)=2K_Y^2-10,\qquad
 h^0(Y,-K_Y)\ge\chi(Y,-K_Y)=1+K_Y^2\ge6 ,
\]
using Serre duality for the second inequality.

Since $M_b$ has rational singularities~\cite{Bou87,She17},
$H^2(M_b,L_b^{-1})=H^2(Y,\pi^*L_b^{-1})$. If nonzero, duality
would give a nonzero section of $K_Y\otimes\pi^*L_b$. Multiplication
by this section would embed $H^0(Y,-K_Y)$ into
$H^0(Y,\pi^*L_b)=H^0(M_b,L_b)$, of dimension three.
This proves the vanishing. The assertion about $P_b(-1)$ follows
since $H^1(M_b,L_b^{-1})=0$ and $L_b^{-1}$ has no sections.
\end{proof}

\subsection{The differential of the map to the plane}
\begin{proposition}\label{prop:three-dimension}
We have $d_a=d_b=2$.
\end{proposition}
\begin{proof}
Let $U$ be general. If $\overline D_U$ is the divisor of $F(U,-)$
on $M_b$, the exact sequence
\[
 0\to L_b^{-1}\to\mathcal O_{M_b}\to
            \mathcal O_{\overline D_U}\to0
\]
and Proposition~\ref{prop:surface} give
$H^1(\overline D_U,\mathcal O)=0$. Thus $H^1(D_U,\mathcal O)^G=0$
by affineness of the good quotient and exactness of invariants.
Write $D^\circ\subset D_U$ for the corank-one locus.
Its complement has codimension at least three in $D_U$ by
Lemma~\ref{lem:three-corank}. Since the hypersurface $D_U$ is
Cohen--Macaulay, local cohomology supported on this complement
vanishes below degree three. Hence
\[
                 H^1(D^\circ,\mathcal O)^G=0.
\]

Let $\xi$ be killed by the differential of $U\mapsto[F(U,-)]$.
It defines a self-extension $0\to U\to\widetilde U\to U\to0$
with off-diagonal arrow blocks $\xi$. The corresponding two-term
resolutions give an exact sequence
\[
 0\to\mathcal E_U\to\mathcal E_{\widetilde U}\to\mathcal E_U\to0 .
\]
This is an extension on $D_U$ itself. Indeed, the middle term
is the cokernel for $U+\epsilon\xi$ over the dual numbers,
viewed as an ordinary module. Its determinant over the dual
numbers is $(1+c\epsilon)F(U,-)$ for some scalar $c$, so the
adjugate identity shows that $F(U,-)$ annihilates the cokernel.

On $D^\circ$ the outer terms are the same line bundle. Thus
the extension splits equivariantly by the displayed vanishing
and reductivity of $G$. Indeed, the extension class belongs to
the invariant part of $H^1(D^\circ,\mathcal O)$, and once a
splitting exists we may take an invariant one. The splitting extends across the omitted
locus since all three sheaves are maximal Cohen--Macaulay on $D_U$
by their length-one resolutions on $X$. By
Proposition~\ref{prop:recover} the original extension splits too.
Indeed the perpendicularity to general $W$ and both Hom vanishings
against the exceptional $D_i$ used there pass from $U$ to its
self-extension, so the same full faithfulness applies.

Consequently $\xi$ is tangent to the change-of-basis orbit.
Conversely the projective determinant is constant along the orbit.
The differential has rank equal to the orbit codimension $d_a$,
so $d_a\le2$. Since $d_a\ge2$, equality holds, and exchanging
the two sides gives $d_b=2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:three}]
It remains to finish the stable case. By Propositions~\ref{prop:surface}
and~\ref{prop:three-dimension}, $P_b$ has degree two and
\[
             P_b(-1)=0,\qquad P_b(0)=1,\qquad P_b(1)=3.
\]
Thus $P_b(N)=\binom{N+2}{2}$, and similarly for $P_a$.
The tableaux following Theorem~\ref{thm:three} show that
both polynomials in the statement occur.
\end{proof}

\subsection*{AI disclaimer}
Apart from minor edits by the author, ChatGPT-6.3 Astra wrote this
entire paper in response to a short series of prompts. The author
contributed none of the mathematics and claims no credit for the
results.

\microtypesetup{deactivate}

\end{document}